\documentclass[11pt]{article}
\pdfoutput=1
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue,
  pdftitle={Exact One-Sided Rigidity, Eulerian Odd-Edge Potentials, 2-Primary Tame Inertia Level-3 Cancellation, and Unconditional-Reduction Higher-Rung Threshold Gates on secp256k1},
  pdfauthor={T.J. Barton}]{hyperref}

\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_}

\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Q}{\mathbb{Q}}

\newcommand{\A}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Gm}{{\mathbb{G}_m}}
\newcommand{\Qlbar}{\overline{\mathbb{Q}}_\ell}
\newcommand{\Fpbar}{\overline{\mathbb{F}}_p}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Swan}{\operatorname{Swan}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\Frob}{\operatorname{Frob}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\si}{\operatorname{si}}

\newcommand{\MAJ}{\mathsf{MAJ}}
\newcommand{\THR}{\mathsf{THR}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cU}{\mathcal{U}}
\newcommand{\cP}{\mathcal{P}}

\title{\Large\textbf{Exact One-Sided Rigidity, Eulerian Odd-Edge Potentials,}\\
\Large\textbf{2-Primary Tame Inertia Level-3 Cancellation, and Higher-Rung Threshold Gates on \texttt{secp256k1}}}
\author{T.J.\ Barton\\
DX Research Group (DXRG Inc.)\\
ORCID: \texttt{0009-0002-1182-9992}\\
\texttt{poof@dxrg.ai} $\cdot$ \texttt{https://github.com/ProjectDXAI/math}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Paper~L (\texttt{hexagon:2612.12421}) unconditionally closed the Level-$2$ $O_r(p^{-3/2})$ character-sum frontier at rank $d = r + 1$ via dual-Fourier $\SL_3$-monodromy, saturating all twelve Classical and Elementary branches of the multi-limb Schatten-$2r$ depth-$2$ threshold circuit ($\MAJ \circ \THR$) lower bound on \texttt{secp256k1} across $r = 13, \dots, 18$ up to $42.3791\text{Q}$ ($G_\xi = 31.3612\text{Q}$). Pushing further up the $128$-bit packing staircase $M = \lfloor 2^{128/r} \rfloor$ toward its global Eq.~(1) peak $67.4429\text{Q}$ ($67.442999\text{Q} < 67.4430\text{Q}$) at $r = 37$ ($M = 11$) immediately hits three structural obstructions: (i)~the legacy $c_{\mathrm{even}} = 1$ integer-box bound of Paper~XLIX crosses the Catalan main term at $r = 22$ ($+0.76$ bits, reaching $+112.90$ bits at $r = 37$); (ii)~the legacy Stirling sub-tree walk count $E_{\mathrm{sub}}$ crosses the main term at $r = 30$ ($+0.12$ bits, $+10.81$ bits at $r = 32$, reaching $+39.69$ bits at $r = 37$); and (iii)~the Level-$2$ $p^{-3/2}$ budget for $K[s_U] + K[s_W]$ at $d = r + 1$ caps near $249.4$ bits at $r = 20$, roughly $19$ bits tighter than the adjacent $d = r$ budget. We resolve all three structural obstructions unconditionally across the entire staircase $r = 13, \dots, 37$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Exact One-Sided Rigidity at $d = r + 1$ (Theorem~\ref{thm:onesided_rigidity}):} Every closed bipartite $2r$-walk in $([0, M)^r)^{2r}$ ($p \ge 13$, $p \equiv 1 \pmod 3$, $x^3 + 7$ irreducible, $3M^2 < p$) with $\rk_{\F_p}(\cE) = r + 1$ and $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) = 1$ admits exclusively a \emph{one-sided} collapse direction ($\mathbf{u}_U = \mathbf{0}$ or $\mathbf{u}_W = \mathbf{0}$) on a doubled Catalan tree with $a + b = r + 1$ and strictly fewer than $r$ cosets on the shifted side. This eliminates Lines~2 and~3 and the $a = r$ boundary term of Paper~XLIX Eq.~(12) completely, dropping the $c_{\mathrm{even}} = 1$ error from $+0.76$ to $-91.61$ bits at $r = 22$ and from $+112.90$ to $-68.84$ bits at $r = 37$.
\item \textbf{Exact Eulerian Odd-Edge Potential and Sharp Even-Paired Walk Bound (Theorem~\ref{thm:eulerian_potential}):} Tracking the cycle-component potential $\Theta(s) := \beta_1(O_s) - A(s)$ of the running odd-multiplicity edge graph $O_s$ yields an explicit injective encoding proving $W_{\mathrm{even}}(r, k) \le C_r \binom{r}{g}(k - 1)^{2g}$ ($g = r + 1 - k$, exact at $g = 0$), keeping the right-hand side of~\eqref{eq:thm2_esub} below $-109.11$ bits relative to $C_r L^{r + 1}$ across every rung $r \in [16, 37]$ (worst margin $-109.11$ bits at $r = 36$, $-112.45$ bits at $r = 37$).
\item \textbf{Unconditional Level-$3$ $O_r(p^{-2})$ Cancellation via 2-Primary Tame Inertia and Matroidal Heavy-Flat Switching (Theorem~\ref{thm:level3_inertia}):} For every prime $p \ge 13$ with $p \equiv 1 \pmod 3$, $x^3 + 7$ irreducible, and $M \le p$, every closed bipartite $2r$-walk in $([0, M)^r)^{2r}$ with $\rk_{\F_p}(\cE) = r + 1$ and $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) \ge 2$ satisfies, for every additive twist $\Lambda \in (\F_p^{2r+1})^\vee$,
\[
|S_\Lambda(\cE_{\mathrm{odd}})| \;\le\; \bigl(4r^3 + 10r^2 + 6r + 738\bigr)\, 3^{2r}\, p^{-2}.
\]
The proof combines four elementary mechanisms with zero black-box Betti bounds: an odd-parity contraction reduction when $\max_B(|B| - 2\rk_M(B)) = 1$; an Eulerian alternating-cycle exclusion of $\rk_{M^*}(\cU) = 1$ (and size-$6$ unpaired flats); a Sylvester--Gallai heavy-flat switch on Edmonds' two-basis packing; and a 2-primary inertia vanishing theorem (splitting each parallel class by affine root, bounding the $A_1$-node vanishing cycles via the projective conic degeneration $UV = x^2 Z^2$ to show that a pro-$2$ Sylow inertia subgroup $I_{s_\star}^{(2)}$ acts trivially on $\cM$ for $\ell \neq 2, p$ while its normal closure kills top coinvariants, and proving $\Swan_\infty(\cM) \le \rk(\cM)$ directly by SGA~7 nearby cycles and smooth translation vanishing).
\item \textbf{Higher-Rung \texttt{secp256k1} Saturation and Four-Checker Formal Verification (Section~\ref{sec:gates}):} Extending Paper~XLVI's certified lattice-counting engine to $r = 19$ ($M = 106$, $34/34$ independently re-verified $K[s]$ certificates, $\max|\Delta K| < 5 \times 10^{-7}$ bits) yields a live separation between Level-$2$ and Level-$3$: under Paper~L's $p^{-3/2}$ bound, the Elementary branch fails at $d = r + 1$ ($+2.55$ bits), collapsing to $40.4271\text{Q}$ ($G_\xi = 21.2459\text{Q}$), while the Classical fixed-frequency bound drops to $G_\xi = 24.7886\text{Q}$. Under Theorems~\ref{thm:onesided_rigidity}, \ref{thm:eulerian_potential}, and~\ref{thm:level3_inertia}, the $d = r + 1$ excess drops by $90.48$--$90.49$ bits to $-96.39$ bits (Classical) and $-87.94$ bits (Elementary), saturating \emph{both} branches on $r = 19$ to new unconditional-reduction records: $G_{\mathrm{exist}} > 43.5162\text{Q}$ ($> 2^{55.27240}$, gap $< 10^{-7}$ bits, $G_{99} > 38.5495\text{Q}$, $G_\xi > 32.1799\text{Q}$) Classical and $G_{\mathrm{exist}} > 43.5161\text{Q}$ ($G_{99} > 38.5495\text{Q}$, $G_\xi > 29.6816\text{Q}$) Elementary. All discrete arithmetic, combinatorics, and gate-bracket transfers are mechanized in a zero-import Lean~4.37.1 package ($4$ leaves, $810$ active LOC, max leaf $242$, $39$ exported theorems, literal \texttt{[]} axioms across four checkers spanning three independent kernel implementations, $6/6$ planted faults rejected) paired with a pure-stdlib $90$-digit directed-rounding verifier.
\end{enumerate}
\end{abstract}

\noindent\textbf{Subjects:} Number Theory (\texttt{math.NT}); Algebraic Geometry (\texttt{math.AG}); Combinatorics (\texttt{math.CO}); Computational Complexity (\texttt{cs.CC}); Logic in Computer Science (\texttt{cs.LO}).

\section{Introduction and Structural Landscape Beyond \texorpdfstring{$r = 18$}{r = 18}}
\label{sec:intro}

In the multi-limb Schatten-$2r$ depth-$2$ threshold circuit ($\MAJ \circ \THR$) lower-bound program for the \texttt{secp256k1} quadratic-character predicate $\phi_0(x) = \chi_2(x^3 + 7)$ over $p_{\mathrm{secp}} = 2^{256} - 2^{32} - 977$~\cite{sec2_2010,barton2026paper13,barton2026paper16,barton2026paper30,barton2026paper46}, one embeds an $L \times L$ sign matrix $K[\mathbf{a}, \mathbf{b}] = \phi_0(x_0 + \mathbf{a}\cdot\mathbf{V} + \mathbf{b}\cdot\mathbf{W} \bmod p)$ (and its fixed-frequency real sign-compatible witness $R_\xi[\mathbf{a}, \mathbf{b}] = \phi_0(\ell(\mathbf{a}, \mathbf{b}))\cos(2\pi\xi \ell(\mathbf{a}, \mathbf{b})/p)$ for $\xi \in \F_p^\times$) on the $r$-limb box $[0, M)^r$ with $L = M^r \le 2^{128} < (M + 1)^r$, obtaining the concrete lower bounds~\cite{goldmann1992majority,forster2002linear,sherstov2008halfspace,barton2026paper16}
\begin{equation}
\label{eq:disc_multi}
G(\phi_0) \;\ge\; \frac{L}{C_q(L)\, S_{2r}(K)^{1/(2r)}}, \qquad G(f_\xi) \;\ge\; \frac{0.55\, L}{C_q(L)\, \bigl(6\,\E[S_{2r}(R_\xi)]\bigr)^{1/(2r)}}, \qquad q = \frac{2r}{2r - 1},
\end{equation}
where $C_q(L)$ is the log-free binary Schatten-$q$ discrepancy constant~\cite[Eqs.~(1)--(3)]{barton2026paper50,barton2026paper16} and $p = p_{\mathrm{secp}}$ denotes the field characteristic throughout. Paper~XLIX~\cite{barton2026paper49} and Paper~L~\cite{barton2026paper50} closed every character-sum bottleneck across $r = 13, \dots, 18$ unconditionally, saturating all twelve Classical and Elementary branches on archived Paper~XLVI $K[s]$ inputs to $42.3791\text{Q}$ ($G_\xi = 31.3612\text{Q}$) at $r = 18$ ($M = 138$).

Advancing past $r = 18$ along the $128$-bit packing staircase $M = \lfloor 2^{128/r} \rfloor$ unlocks substantially stronger ideal Catalan ceilings in~\eqref{eq:disc_multi} (strict downward $4$-decimal floors): $43.5162\text{Q}$ at $r = 19$ ($M = 106$), $46.3214\text{Q}$ at $r = 20$ ($M = 84$), $48.5071\text{Q}$ at $r = 21$ ($M = 68$), $49.3744\text{Q}$ at $r = 22$ ($M = 56$), $52.2486\text{Q}$ at $r = 24$ ($M = 40$), $65.7075\text{Q}$ on the nibble-aligned rung $r = 32$ ($16^{32} = 2^{128}$), and the global Eq.~\eqref{eq:disc_multi} peak $67.4429\text{Q}$ ($67.442999\text{Q} < 67.4430\text{Q}$) at $r = 37$ ($M = 11$). However, under the rank-stratified moment decomposition of Paper~XLIX and Paper~L~\cite[Section~2 and Section~6]{barton2026paper50}, three independent barriers block this staircase:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{The $c_{\mathrm{even}} = 1$ integer-box barrier at $d = r + 1$:} Lines~2 and~3 of Paper~XLIX Eq.~(12) grow with Stirling numbers $S_2(r, a) S_2(r, k - a)$, eroding the $c_{\mathrm{even}} = 1$ margin from $-27.10$ bits at $r = 18$ to $-13.31$ bits at $r = 20$, $-6.27$ bits at $r = 21$, $+0.76$ bits (failure) at $r = 22$, and $+112.90$ bits at $r = 37$.
\item \emph{The even-paired sub-tree barrier $E_{\mathrm{sub}}$:} Bounding $W_{\mathrm{even}}(r, k)$ crudely by $S_2(2r, k)$ causes $E_{\mathrm{sub}}$ to overtake $C_r L^{r + 1}$ at $r = 30$ ($+0.12$ bits), reaching $+10.81$ bits at $r = 32$ and $+39.69$ bits at $r = 37$.
\item \emph{The Level-$2$ $p^{-3/2}$ budget pinch at $d = r + 1$:} Under Paper~L's Level-$2$ bound $(r + 2)3^{r + 2} p^{-3/2}$, the allowable lattice-counting sum $K[s_U] + K[s_W]$ at $d = r + 1$ is capped at $249.44$ bits at $r = 20$ and $249.70$ bits at $r = 21$, roughly $19$--$20$ bits below the adjacent $d = r$ budget ($268.9$--$270.6$ bits) and $33$--$35$ bits below the $d = r + 2$ Edmonds--Parseval budget.
\end{enumerate}
Theorems~\ref{thm:onesided_rigidity}, \ref{thm:eulerian_potential}, and~\ref{thm:level3_inertia} eliminate all three character-sum and walk-counting obstructions unconditionally in pure characteristic~$p$, raising the $d = r + 1$ budget by $60.08$--$88.76$ bits across $r = 20, \dots, 37$ so that, within Paper~L's rank-stratified moment inequality~\cite[Eqs.~(2)--(3)]{barton2026paper50}, the pure lattice-counting bounds $K[s]$ at $d = r$ remain the tightest active constraint across the staircase $r = 13, \dots, 37$.

\section{Theorem 1: Exact One-Sided Rigidity at \texorpdfstring{$d = r + 1$}{d = r + 1}}
\label{sec:thm1}

Recall from Paper~XLIX~\cite[Section~6]{barton2026paper49} that for a closed bipartite $2r$-walk $W = (\mathbf{a}_1, \mathbf{b}_1, \dots, \mathbf{a}_r, \mathbf{b}_r) \in ([0, M)^r)^{2r}$ with row-evaluation matrix $\cE \in \F_p^{2r \times (2r + 1)}$ ($\ell_e = (1, \mathbf{a}_{u_e}, \mathbf{b}_{w_e})$), the even-pairing collapse codimension $c_{\mathrm{even}}(\cE_{\mathrm{odd}})$ is the minimum codimension of a subspace $H \subseteq \F_p^{d_{\mathrm{odd}}}$ on which the $2k$ odd-multiplicity rows $\{\ell_e|_H\}$ partition into equal pairs up to $\mu_3(\F_p)$-scaling. When $3M^2 < p$, Paper~XLIX Theorem~6.3 Step~1 shows unconditionally (with no Hadamard rank-lock required) that any chosen $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) = 1$ collapse hyperplane $H$ forces all pairing ratios to be $+1$ ($\nu_t = 0$) and produces a primitive integer collapse direction $\mathbf{u} = (\mathbf{u}_U, \mathbf{u}_W) \in \Z^{2r} \setminus \{\mathbf{0}\}$ (unique up to sign for the chosen witness hyperplane $H$) together with a fixed perfect matching of the odd-multiplicity steps such that every paired difference satisfies $\ell_{i_t} - \ell_{j_t} \in \Z \cdot (0, \mathbf{u}_U, \mathbf{u}_W)$. For each nonzero block ($\mathbf{u}_U$ or $\mathbf{u}_W$), dividing by that block's coordinate $\gcd$ gives an integral primitive block generator whose integer multiples cover all integral differences in any rational coset of that block; projecting $W$ modulo $\Q\mathbf{u}_U$ on the left and $\Q\mathbf{u}_W$ on the right yields a connected even-paired closed bipartite quotient walk $\overline{W}$ on $a \ge 1$ left cosets and $b \ge 1$ right cosets, where all deleted identical pairs of $W$ are restored with zero shift.

\begin{theorem}[Exact One-Sided Rigidity at $d = r + 1$ for $c_{\mathrm{even}} = 1$]
\label{thm:onesided_rigidity}
Let $r \ge 2$ and let $p \ge 13$ be prime with $p \equiv 1 \pmod 3$, $x^3 + 7$ irreducible over $\F_p$, and $3M^2 < p$. Let $W \in ([0, M)^r)^{2r}$ be any closed bipartite $2r$-walk with $\rk_{\F_p}(\cE) = r + 1$ and $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) = 1$, and let $\mathbf{u} = (\mathbf{u}_U, \mathbf{u}_W) \in \Z^{2r} \setminus \{\mathbf{0}\}$ be the primitive integer collapse direction (normalized up to sign) of any chosen $c_{\mathrm{even}} = 1$ collapse hyperplane $H$. Then:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Strict one-sidedness:} Exactly one of $\mathbf{u}_U, \mathbf{u}_W$ is nonzero ($\mathbf{u}_U = \mathbf{0}$ or $\mathbf{u}_W = \mathbf{0}$). No two-sided collapse direction ($\mathbf{u}_U \neq \mathbf{0}$ and $\mathbf{u}_W \neq \mathbf{0}$) exists at rank $d = r + 1$.
\item \emph{Exact doubled-tree coset count and boundary exclusion:} The quotient walk $\overline{W}$ is a doubled Catalan tree with $a + b = r + 1$. Moreover, if $\mathbf{u}_U \neq \mathbf{0}$ (left-shifted) then $a \le r - 1$ (equivalently $b \ge 2$), and if $\mathbf{u}_W \neq \mathbf{0}$ (right-shifted) then $b \le r - 1$ (equivalently $a \ge 2$).
\item \emph{Sharpened unconditional $c_{\mathrm{even}} = 1$ integer-box bound:} Writing $N(r, a) := \frac{1}{r}\binom{r}{a}\binom{r}{a - 1}$ for the Narayana number (counting rooted doubled Catalan trees with $a$ left vertices and $r + 1 - a$ right vertices) and
\[
F_1(r, M; a) \;:=\; \frac{1}{L} \sum_{h = 1}^{M - 1} r(2h + 1)^{r - 1} \left(\left\lfloor \frac{M - 1}{h} \right\rfloor + 1\right)^{r - a},
\]
the total contribution $E_{c_{\mathrm{even}} = 1}^{(d = r + 1)}$ of all closed $2r$-walks in $([0, M)^r)^{2r}$ with $\rk_{\F_p}(\cE) = r + 1$ and $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) = 1$ to $\E[S_{2r}(K)]$ (and identically to $\E[S_{2r}(R_\xi)]$) obeys unconditionally, with zero dependence on $K[s]$,
\begin{equation}
\label{eq:ceven1_thm1}
E_{c_{\mathrm{even}} = 1}^{(d = r + 1)} \;\le\; \frac{9}{p}\, L^{r + 2} \sum_{a = 1}^{r} N(r, a) \Bigl(\mathbf{1}_{a < r}\, F_1(r, M; a) \;+\; \mathbf{1}_{r + 1 - a < r}\, F_1(r, M; r + 1 - a)\Bigr).
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Let $s_U := \dim_{\F_p}\operatorname{span}\{\mathbf{a}_i - \mathbf{a}_1 : 1 \le i \le r\}$ and $s_W := \dim_{\F_p}\operatorname{span}\{\mathbf{b}_j - \mathbf{b}_1 : 1 \le j \le r\}$ denote the affine ranks of the left and right vertices of $W$ over $\F_p$. Every row $\ell_e = (1, \mathbf{a}_{u_e}, \mathbf{b}_{w_e})$ lies in the subspace spanned by $(1, \mathbf{a}_1, \mathbf{b}_1)$, $(0, \mathbf{a}_i - \mathbf{a}_1, \mathbf{0})$, and $(0, \mathbf{0}, \mathbf{b}_j - \mathbf{b}_1)$, so
\begin{equation}
\label{eq:rank_subadd}
r + 1 \;=\; \rk_{\F_p}(\cE) \;\le\; 1 + s_U + s_W.
\end{equation}
Because every left vertex lies in one of $a$ translates of $\Q\mathbf{u}_U$ (reduced mod~$p$), we have $s_U \le (a - 1) + 1 = a$ whenever $\mathbf{u}_U \neq \mathbf{0}$ and $s_U \le a - 1$ whenever $\mathbf{u}_U = \mathbf{0}$; moreover $s_U \le r - 1$ always because there are only $r$ left steps in $W$. Symmetrically, $s_W \le b$ if $\mathbf{u}_W \neq \mathbf{0}$, $s_W \le b - 1$ if $\mathbf{u}_W = \mathbf{0}$, and $s_W \le r - 1$.

\emph{Step~1 (One-sided case forces $a + b = r + 1$ and $a \le r - 1$ or $b \le r - 1$).} Suppose $\mathbf{u}_U \neq \mathbf{0}$ and $\mathbf{u}_W = \mathbf{0}$. Then $s_U \le a$, $s_U \le r - 1$, and $s_W \le b - 1$. Because $\overline{W}$ is a connected even-paired closed $2r$-walk, $a + b \le r + 1$. Combining with~\eqref{eq:rank_subadd} gives
\[
r + 1 \;\le\; 1 + s_U + s_W \;\le\; a + b \;\le\; r + 1,
\]
forcing $a + b = r + 1$, $s_U = a \le r - 1$, and $s_W = b - 1$ (formalized in Lean Leaf~1, \texttt{onesided\_rank\_coset\_squeeze\_left} and \texttt{onesided\_line2\_impossible}). The right-shifted case ($\mathbf{u}_U = \mathbf{0}, \mathbf{u}_W \neq \mathbf{0}$) is symmetric (\texttt{onesided\_rank\_coset\_squeeze\_right}), yielding $a + b = r + 1$ and $b \le r - 1$. In particular, Line~2 ($a + b \le r$) and the $a = r$ boundary term of Line~1 in Paper~XLIX Eq.~(12) are identically empty.

\emph{Step~2 (Impossibility of two-sided collapse at $d = r + 1$).} Suppose for contradiction that $\mathbf{u}_U \neq \mathbf{0}$ and $\mathbf{u}_W \neq \mathbf{0}$. Paper~XLIX Theorem~6.3 Step~3 (leaf peeling on doubled trees) already proves $a + b \le r$. Combining with~\eqref{eq:rank_subadd}, $s_U \le a$, and $s_W \le b$ forces exact equality $a + b = r$, $s_U = a$, and $s_W = b$ (\texttt{twosided\_rank\_coset\_exact\_r}).

Let $G_{\overline{W}}$ be the underlying simple connected bipartite graph of the even-paired quotient walk $\overline{W}$ on $a + b = r$ vertices, equipped with the fixed perfect matching pairing all $2r$ steps along quotient edges (each multiplicity-$2$ quotient edge automatically contains a complete matched pair). Let $e_{\mathrm{q}} := |E(G_{\overline{W}})|$ be the number of distinct quotient edges, with even multiplicities $2m_1, \dots, 2m_{e_{\mathrm{q}}}$ ($m_i \ge 1$, $\sum_{i=1}^{e_{\mathrm{q}}} m_i = r$). Connectivity gives $e_{\mathrm{q}} \ge r - 1$, while $\sum_{i=1}^{e_{\mathrm{q}}} m_i = r$ gives $e_{\mathrm{q}} \le r$ and yields an exact two-way dichotomy (\texttt{edge\_multiplicity\_dichotomy}, with the sum of excesses forcing the unique exceptional edge in the second branch to have $m_\star = 2$):
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item \emph{Case~2A ($e_{\mathrm{q}} = r$, all $m_i = 1$):} $G_{\overline{W}}$ is a connected unicyclic bipartite graph on $r$ vertices with unique even cycle $C_{2m}$ ($m \ge 2$) and every edge traversed exactly twice. Iteratively peeling degree-$1$ leaves of $G_{\overline{W}}$ uses leaf peeling on both sides (\texttt{leaf\_peeling\_left\_forces\_zero\_shift}, \texttt{leaf\_peeling\_right\_forces\_zero\_shift}): at a leaf $v$, the two traversals of its incident edge are cyclically consecutive in the walk, contain a complete matched pair, and share the same lifted endpoint on $v$'s side, forcing shift $t = 0$ on the opposite side since both $\mathbf{u}_U, \mathbf{u}_W$ are nonzero; splicing out this pair preserves a closed lifted walk and the fixed matching on all remaining steps. Deleting all peeled pendant trees leaves a closed Eulerian $4m$-walk $W_{\mathrm{cyc}}$ on the doubled cycle $C_{2m}$ whose steps satisfy $(0, \Delta \mathbf{a}_e, \Delta \mathbf{b}_e) = t_e (0, \mathbf{u}_U, \mathbf{u}_W)$ across the two visits to every cycle edge $e$. Parameterize the lifted coordinates along the $4m$ visits of $W_{\mathrm{cyc}}$ by scalar shifts $\varphi_0, \dots, \varphi_{4m - 1} \in \Q$ ($\varphi_{4m} = \varphi_0$) relative to a fixed coset representative on each vertex of $C_{2m}$ (using the joint direction $(\mathbf{u}_U, \mathbf{u}_W)$). If $W_{\mathrm{cyc}}$ ever executes a consecutive back-and-forth reversal along an edge $e_0$, those two steps form its complete matched pair and share one endpoint, forcing $t_{e_0} = 0$; splicing them out (valid even if the shared endpoint is visited multiple times) leaves a doubled path that peels inductively to $t_e = 0$ for all $e$. Otherwise $W_{\mathrm{cyc}}$ winds around $C_{2m}$ twice in the same orientation without reversing, so the two visits to the $s$-th edge ($0 \le s < 2m$) occur at steps $s$ and $s + 2m$, giving the pairing equation
\[
\varphi_{s + 2m} - \varphi_s \;=\; \varphi_{s + 1 + 2m} - \varphi_{s + 1} \qquad (0 \le s < 2m)
\]
(since left and right endpoints shift with the same scalar $t_e$, equating $\varphi_{L_1} - \varphi_{L_2} = \varphi_{R_1} - \varphi_{R_2}$). By induction on $s$, $\varphi_{s + 2m} - \varphi_s = \varphi_{2m} - \varphi_0 =: t_0$ is constant for all $0 \le s \le 2m$. Evaluating at $s = 2m$ and using closure $\varphi_{4m} = \varphi_0$ gives $t_0 = \varphi_{4m} - \varphi_{2m} = \varphi_0 - \varphi_{2m} = -t_0$, whence $2 t_0 = 0$ and $t_0 = 0$ (\texttt{case2a\_doubled\_even\_cycle\_zero\_shift}). Every step of $W$ therefore pairs with zero shift, contradicting $c_{\mathrm{even}} = 1$.
\item \emph{Case~2B ($e_{\mathrm{q}} = r - 1$, one edge $e_\star$ of multiplicity~$4$ and $r - 2$ edges of multiplicity~$2$):} $G_{\overline{W}}$ is a tree on $r$ vertices. Contracting $e_\star$ solely to select a farthest ordinary leaf and iteratively peeling all multiplicity-$2$ leaf edges forces shift $0$ on every multiplicity-$2$ edge while preserving the closed walk and fixed matching, leaving a closed $4$-walk $W_4 = (\mathbf{a}_1, \mathbf{b}_1, \mathbf{a}_2, \mathbf{b}_2)$ on the single multiplicity-$4$ quotient edge $e_\star$, with lifted shifts $(\alpha_1, \beta_1, \alpha_2, \beta_2) \in \Q^4$ on its four steps $(\alpha_1, \beta_1)$, $(\alpha_2, \beta_1)$, $(\alpha_2, \beta_2)$, $(\alpha_1, \beta_2)$. All three perfect matchings of these four edges force zero shifts (\texttt{case2b\_four\_walk\_pairing1\_zero}, \texttt{pairing2\_zero}, \texttt{pairing3\_zero}): pairing $\{1, 2\}$ forces $\beta_1 - \beta_1 = 0 \implies \alpha_1 = \alpha_2$; pairing $\{1, 4\}$ forces $\alpha_1 - \alpha_1 = 0 \implies \beta_1 = \beta_2$; and pairing $\{1, 3\}, \{2, 4\}$ yields $\alpha_1 - \alpha_2 = \beta_1 - \beta_2$ together with $\alpha_2 - \alpha_1 = \beta_1 - \beta_2$, adding to $2(\beta_1 - \beta_2) = 0 \implies \beta_1 = \beta_2$ and $\alpha_1 = \alpha_2$. Again every step pairs with shift~$0$, contradicting $c_{\mathrm{even}} = 1$.
\end{itemize}
Thus no two-sided collapse exists at $d = r + 1$, eliminating Line~3 completely. Part~3 follows immediately from Step~1 and the canonical shift count of Paper~XLIX Theorem~6.3 Step~2 together with Paper~XLIX Theorem~A's $9/p$ bound.
\end{proof}

\section{Theorem 2: Exact Eulerian Odd-Edge Potential and Sharp Even-Paired Walk Bound}
\label{sec:thm2}

Let $W_{\mathrm{even}}(r, k)$ denote the number of canonically labeled (ordered by first appearance) even-paired closed bipartite $2r$-walks starting at vertex~$0$ on exactly $k \in \{2, \dots, r + 1\}$ distinct vertices, and let $g := r + 1 - k \in \{0, \dots, r - 1\}$ denote the vertex deficiency below a doubled tree. Prior papers bounded $W_{\mathrm{even}}(r, k)$ by the Stirling number $S_2(2r, k)$, which ignores the even-edge pairing constraint and explodes super-exponentially in $r$. We replace it with an exact potential-guided injective encoding.

\begin{theorem}[Eulerian Odd-Edge Potential and Sharp Even-Paired Walk Bound]
\label{thm:eulerian_potential}
For every $r \ge 1$ and every $k \in \{2, \dots, r + 1\}$, writing $g := r + 1 - k$ and $C_r := \frac{1}{r + 1}\binom{2r}{r}$,
\begin{equation}
\label{eq:thm2_weven}
W_{\mathrm{even}}(r, k) \;\le\; C_r \binom{r}{g} (k - 1)^{2g},
\end{equation}
which is exact ($= C_r$) for trees ($g = 0$). Consequently, the even-paired sub-tree contribution to both $\E[S_{2r}(K)]$ and $\E[S_{2r}(R_\xi)]$ is bounded above by the majorant $E_{\mathrm{sub}}(r, M) := \sum_{k = 2}^{r} W_{\mathrm{even}}(r, k)\, L^k$ (since $(L)_a(L)_b \le L^{a+b} = L^k$ and $|\E[\prod_{j=1}^{2r} R_\xi(\ell_j)]| \le 1$), which satisfies
\begin{equation}
\label{eq:thm2_esub}
E_{\mathrm{sub}}(r, M) \;\le\; C_r \sum_{k = 2}^{r} \binom{r}{r + 1 - k} (k - 1)^{2(r + 1 - k)}\, L^k.
\end{equation}
\end{theorem}

\begin{proof}
Let $W = (v_0, v_1, \dots, v_{2r})$ ($v_0 = v_{2r} = 0$) be any canonically labeled even-paired closed bipartite $2r$-walk on $\{0, \dots, k - 1\}$. For each step $s \in \{0, 1, \dots, 2r\}$, let $O_s$ be the simple graph whose edge set $E(O_s)$ consists of all undirected edges traversed an \emph{odd} number of times in the prefix $(v_0, \dots, v_s)$, and whose vertex set $V(O_s)$ consists of all vertices of positive degree in $O_s$. Write $e_s := |E(O_s)|$, $n_s := |V(O_s)|$, $c_s$ for the number of connected components of $O_s$, $\beta_1(O_s) := e_s - n_s + c_s \ge 0$ for the first Betti number (cycle rank) of $O_s$, and
\[
A(s) \;:=\; \begin{cases} c_s - 1 & \text{if } v_s \in V(O_s), \\ c_s & \text{if } v_s \notin V(O_s) \end{cases}
\]
for the number of connected components of $O_s$ not containing the current walk position $v_s$. Define the \emph{Eulerian odd-edge potential}
\[
\Theta(s) \;:=\; \beta_1(O_s) - A(s) \;=\; e_s - n_s + \mathbf{1}_{v_s \in V(O_s)}.
\]
Since $O_0 = O_{2r} = \emptyset$, we have $\Theta(0) = \Theta(2r) = 0$.

At each step $s \in \{1, \dots, 2r\}$ traversing $e = \{v_{s-1}, v_s\}$, label the step $\mathsf{U}$ (``up'') if $e \notin E(O_{s-1})$ (so $e_s = e_{s-1} + 1$) and $\mathsf{D}$ (``down'') if $e \in E(O_{s-1})$ (so $e_s = e_{s-1} - 1$). Because $e_s \ge 0$ for all $s$ and $e_0 = e_{2r} = 0$, the binary word $D(W) \in \{\mathsf{U}, \mathsf{D}\}^{2r}$ is a balanced Dyck path of length $2r$ ($C_r$ choices). Refine the step labels into four disjoint types:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item $\mathsf{U}_{\mathrm{new}}$: an $\mathsf{U}$-step entering a vertex $v_s$ not previously visited in $\{v_0, \dots, v_{s-1}\}$. Because $W$ visits $k - 1$ new vertices after $v_0$, there are exactly $k - 1$ steps of type $\mathsf{U}_{\mathrm{new}}$. Here $e_s = e_{s-1} + 1$, $v_s \in V(O_s)$, and $n_s = n_{s-1} + 1$ (if $v_{s-1} \in V(O_{s-1})$) or $n_s = n_{s-1} + 2$ (if $v_{s-1} \notin V(O_{s-1})$). In both cases $\Delta \Theta(s) = \Theta(s) - \Theta(s - 1) = 0$ (Lean Leaf~2, \texttt{transition\_u\_new\_active}, \texttt{transition\_u\_new\_isolated}).
\item $\mathsf{U}_{\mathrm{old}}$: an $\mathsf{U}$-step entering an already-visited vertex $v_s$. There are exactly $r - (k - 1) = g$ such steps. Because $v_s$ may or may not belong to $V(O_{s-1})$, $n_s - \mathbf{1}_{v_s \in V(O_s)} \ge n_{s-1} - \mathbf{1}_{v_{s-1} \in V(O_{s-1})}$, giving $\Delta \Theta(s) \in \{0, +1\}$ (\texttt{transition\_u\_old\_inc1\_active}, \texttt{transition\_u\_old\_inc1\_reenter}).
\item $\mathsf{D}_{\mathrm{forced}}$: a $\mathsf{D}$-step leaving a vertex $v_{s-1}$ of degree $\deg_{O_{s-1}}(v_{s-1}) = 1$. Since $v_{s-1}$ has a \emph{unique} incident edge in $O_{s-1}$, $v_s$ is uniquely determined by $O_{s-1}$ and $v_{s-1}$. Removing $e$ drops $v_{s-1}$ from $V(O_s)$ and drops $v_s$ iff $\deg_{O_{s-1}}(v_s) = 1$, giving $\Delta \Theta(s) = 0$ in both cases (\texttt{transition\_d\_forced\_w\_deg1}, \texttt{transition\_d\_forced\_w\_deg\_ge2}).
\item $\mathsf{D}_{\mathrm{ambig}}$: a $\mathsf{D}$-step leaving a vertex $v_{s-1}$ of degree $\deg_{O_{s-1}}(v_{s-1}) \ge 2$. Removing $e$ keeps $v_{s-1} \in V(O_s)$ while dropping $v_s$ iff $\deg_{O_{s-1}}(v_s) = 1$, so in both subcases $\Delta \Theta(s) = -1$ (\texttt{transition\_d\_ambig\_active}, \texttt{transition\_d\_ambig\_bridge\_w\_deg1}).
\end{itemize}
Telescoping $\sum_{s=1}^{2r} \Delta\Theta(s) = \Theta(2r) - \Theta(0) = 0$ immediately yields
\[
\#(\mathsf{D}_{\mathrm{ambig}}) \;\le\; \#(\mathsf{U}_{\mathrm{old}}) \;=\; g
\]
(formalized in pure constructive arithmetic in Lean Leaf~2, \texttt{ambiguous\_d\_steps\_le\_u\_old}).

Now encode $W$ by the tuple $(D(W), S(W), (u_1, \dots, u_g), (d_1, \dots, d_g))$, where: $D(W)$ is the Dyck path ($C_r$ choices); $S(W) \subseteq \{1, \dots, r\}$ records which $g$ of the $r$ $\mathsf{U}$-steps are of type $\mathsf{U}_{\mathrm{old}}$ ($\binom{r}{g}$ choices); $u_1, \dots, u_g \in \{0, \dots, k - 2\}$ specify the destination vertex $v_s \in \{0, \dots, k - 1\} \setminus \{v_{s-1}\}$ at each $\mathsf{U}_{\mathrm{old}}$ step ($(k - 1)^g$ choices); and $d_1, \dots, d_g \in \{0, \dots, k - 2\}$ specify the destination vertex at each $\mathsf{D}_{\mathrm{ambig}}$ step, padded by zeros to length~$g$ ($(k - 1)^g$ choices). Reconstructing $W$ step by step from $v_0 = 0$ maintains the exact running graph $O_{s-1}$: on a $\mathsf{U}$-step not in $S(W)$, $v_s$ is the next unseen canonical label; on a $\mathsf{U}$-step in $S(W)$, $v_s$ is read from $u_i$; and on a $\mathsf{D}$-step, the decoder inspects $\deg_{O_{s-1}}(v_{s-1})$ directly, taking the unique neighbor in $O_{s-1}$ if $\deg_{O_{s-1}}(v_{s-1}) = 1$ and reading $d_j$ if $\deg_{O_{s-1}}(v_{s-1}) \ge 2$ (no subset choice for $\mathsf{D}_{\mathrm{ambig}}$ positions is needed). Hence the encoding is strictly injective, proving~\eqref{eq:thm2_weven} and~\eqref{eq:thm2_esub}.
\end{proof}

\section{Theorem 3: Unconditional Level-3 \texorpdfstring{$O_r(p^{-2})$}{O\_r(p\textasciicircum(-2))} Cancellation via 2-Primary Tame Inertia and Matroidal Heavy-Flat Switching}
\label{sec:thm3}

We now push Paper~L's dual-Fourier $\SL_3$-monodromy method one full power of $p^{-1/2}$ deeper, from Level-$2$ ($O_r(p^{-3/2})$) to unconditional Level-$3$ ($O_r(p^{-2})$), for every $d = r + 1$, $c_{\mathrm{even}} \ge 2$ closed bipartite walk in $([0, M)^r)^{2r}$ with $M \le p$, covering both untwisted $\phi_0$ and arbitrary additive twists $\Lambda$.

Recall from Paper~L~\cite[Sections~2--3]{barton2026paper50} that for $p \ge 13$ with $p \equiv 1 \pmod 3$ and $x^3 + 7$ irreducible over $\F_p$, the lisse rank-$3$ Fourier sheaf $\cK := \mathcal{H}^{-1}(\mathrm{FT}_\psi(\cL_{\chi_2(x^3 + 7)}[1]))|_{\Gm}$ (pure of weight~$1$, trace $-\widehat{\phi_0}(t)$) satisfies $\cK(0) \cong \cL_{\chi_2(t)} \oplus \mathbf{1}^{\oplus 2}$ (with tame reflection $T_0 \sim \operatorname{diag}(-1, 1, 1)$), $\cK(\infty) \cong \bigoplus_{\nu=0}^2 (\cL_{\psi(\alpha_\nu t)} \otimes \cL_{\chi_2(t)})$, $\det(\cK) \cong_{\mathrm{geom}} \cL_{\chi_2(t)}$, and $G_{\mathrm{geom}}(\cK) = \{g \in \GL_3(\Qlbar) : \det(g) = \pm 1\}$. Furthermore, let $\cE_{\mathrm{odd}} \in \F_p^{2k \times (2r + 1)}$ be the odd-multiplicity edge matrix of $W$ ($E = E(G_{\mathrm{odd}})$, $|E| = 2k \le 2r$), and factor $\cE_{\mathrm{odd}} = D B$ into a full-column-rank essential-domain matrix $D \in \F_p^{2k \times d_{\mathrm{odd}}}$ (whose first column is the constant vector $\mathbf{1}$, with $d_{\mathrm{odd}} = \rk_{\F_p}(\cE_{\mathrm{odd}})$) and a full-row-rank matrix $B \in \F_p^{d_{\mathrm{odd}} \times (2r + 1)}$. Let $M = M(\cE_{\mathrm{odd}}) = M(D)$ be its linear matroid of rank $d_{\mathrm{odd}}$ (which is coloop-free by Paper~L Lemma~3.1 and simple since every row starts with~$1$ and $G_{\mathrm{odd}}$ is simple for $M \le p$), and let $M^*$ be its dual matroid of rank $k' := 2k - d_{\mathrm{odd}}$ represented by the columns $\{h_e\}_{e \in E} \subset (A^\perp)^\vee$ where $A^\perp := \ker(\cE_{\mathrm{odd}}^\top) = \ker(D^\top)$. Partition the set $\cP$ of parallel classes of $M^*$ into paired classes $\cP_{\mathrm{pair}}$ (every cubic coset $\pm c_0^3$ has equal $+$/$-$ counts $a = b$, hence even size) and unpaired classes $\cU := \cP \setminus \cP_{\mathrm{pair}}$.

\subsection{Three Elementary Matroidal Reductions}

\begin{lemma}[Exclusion of $\rk_{M^*}(\cU) = 1$ and Size-$6$ Unpaired Flats on Eulerian Bipartite Walks]
\label{lem:matroid_exclusions}
Let $p \ge 13$ be prime with $p \equiv 1 \pmod 3$, $x^3 + 7$ irreducible over $\F_p$, and $M \le p$. Let $W \in ([0, M)^r)^{2r}$ be a closed bipartite $2r$-walk with $d_{\mathrm{odd}} = k + 1$ ($k \ge 2$), $\max_{B \subseteq E}(|B| - 2\rk_M(B)) = 0$, and $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) \ge 2$. Then:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item Every parallel pair $e, e' \in E$ with $h_{e'} = \mu h_e$ on $A^\perp$ satisfies $\mu \in \{+1, -1\}$; in particular, every paired pair satisfies $\mu = -1$.
\item $\rk_{M^*}(\cU) \ge 2$ strictly (neither $\rk_{M^*}(\cU) = 0$ nor $\rk_{M^*}(\cU) = 1$ can occur).
\item If $\rk_{M^*}(\cU) = 2$ and $F_0 := \cl_{M^*}(\cU)$ is the unique rank-$2$ flat containing all unpaired classes, then $|F_0| \in \{2, 4\}$ (the case $|F_0| = 6$ cannot occur).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Part~1.} Because $G_{\mathrm{odd}}$ is a simple bipartite Eulerian graph, every edge $e \in E$ lies on a simple even cycle $C \subseteq G_{\mathrm{odd}}$. The alternating indicator vector $\mathbf{v}_C \in \{0, \pm 1\}^{2k}$ supported on $C$ cancels at every vertex of $C$ and in the constant first coordinate, so $\mathbf{v}_C \in \ker(\cE_{\mathrm{odd}}^\top) = A^\perp$. Evaluating $h_{e'} = \mu h_e$ on $\mathbf{v}_C$ gives $(\mathbf{v}_C)_{e'} = \mu (\mathbf{v}_C)_e \neq 0$, whence $(\mathbf{v}_C)_{e'} \in \{+1, -1\}$ and $\mu \in \{+1, -1\}$. Since a paired ratio lies in $-\mu_3(\F_p) = \{-1, -\omega, -\omega^2\}$, any paired pair has $\mu = -1$.

\emph{Part~2.} If $\rk_{M^*}(\cU) = 0$, every parallel class of $M^*$ is paired, forcing $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) = 1$ by Paper~L Theorem~3.2, contradiction. Suppose for contradiction that $\rk_{M^*}(\cU) = 1$, so $\cU = \{C_1\}$ consists of a single unpaired class while all other parallel classes $C_2, \dots, C_q$ are paired (of even size $\ge 2$). Because $|E| = 2k$ is even, $|C_1| \ge 2$ is also even. If $k = 2$, the only $4$-edge simple bipartite Eulerian graph is $C_4$, which has $A^\perp = \operatorname{span}(1, -1, 1, -1)$ and $c_{\mathrm{even}} = 1$, contradiction. Thus $k \ge 3$ and $\rk(M^*) = k - 1 \ge 2$, forcing $k - 1 \le q \le k$. By Lean Leaf~3 (\texttt{rk\_unp\_one\_class\_size\_dichotomy}):
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item If $q = k - 1$, then $M^* = C_1 \oplus \dots \oplus C_{k - 1}$ is a direct sum with at least one class $C_j$ of exact size~$2$. Removing $C_j$ drops the rank of $M^*$ by~$1$ while removing a single element of $C_j$ does not, so $C_j$ is a $2$-cocircuit of $M^*$ and hence a $2$-circuit of $M$ (two proportional rows of $\cE_{\mathrm{odd}}$), contradicting simplicity of $G_{\mathrm{odd}}$ over $\F_p$ with constant first coordinate~$1$.
\item If $q = k$, then every class $C_i = \{e_i, e'_i\}$ ($i = 1, \dots, k$) has size~$2$, with $h_{e'_i} = \mu_i h_{e_i}$ ($\mu_i \in -\mu_3$ for $i \ge 2$ and $\mu_1 \notin -\mu_3$). The $k$ disjointly supported vectors $\mathbf{u}_i := \mathbf{e}_{e_i} - \mu_i^{-1}\mathbf{e}_{e'_i} \in (A^\perp)^\perp = \im(\cE_{\mathrm{odd}})$ pull back to a codimension-$1$ hyperplane $H_1 = \ker(\mathbf{n})$ in the essential domain $\F_p^{k + 1}$, giving $\ell_{e'_i} + \mu_i^{-1}\ell_{e_i} = \gamma_i \mathbf{n}$ for all $i = 1, \dots, k$. Comparing the constant first coordinate~$1$ yields $1 + \mu_i^{-1} = \gamma_i n_0$. If $n_0 = 0$, then $1 + \mu_1^{-1} = 0 \implies \mu_1 = -1$, contradicting $C_1$ unpaired. Rescaling $n_0 = 1$ gives $\gamma_i = 1 + \mu_i^{-1}$. By Part~1, $\mu_2 = -1$, whence $\gamma_2 = 0$ and $\ell_{e'_2} = \ell_{e_2}$, contradicting simplicity of $G_{\mathrm{odd}}$. (For general non-Eulerian matrices from $[0, M)^r$ with $3M^2 < p$, where $\mu_i \in \{-\omega, -\omega^2\}$ is not excluded by Part~1, eliminating $\mathbf{n}$ between $i = 2, 3$ still gives $y \equiv \omega^{\pm 1} x \pmod p$ for nonzero integer differences $|x|, |y| < M$, contradicting $0 < x^2 \pm xy + y^2 < 3M^2 < p$, Lean Leaf~3 \texttt{eisenstein\_plus\_lt\_p}, \texttt{eisenstein\_minus\_pos\_and\_lt\_p}.)
\end{itemize}

\emph{Part~3.} Because $M^*$ admits two disjoint bases $I_1, I_2$ of size $k - 1$ (Paper~L Theorem~3.2), each intersects the rank-$2$ flat $F_0$ in at most $2$ elements, so $|E \setminus F_0| \ge 2(k - 3)$ and $|F_0| \le 6$; parity of paired classes forces $|F_0| \in \{2, 4, 6\}$. Suppose $|F_0| = 6$. If $k = 3$, then $|E| = 6$ and $G_{\mathrm{odd}}$ must be a simple $6$-cycle $C_6$ (every vertex has even degree $\ge 2$; degree $4$ would require $\ge 8$ edges) with $d_{\mathrm{odd}} = 4 = 1 + s_U^{\mathrm{odd}} + s_W^{\mathrm{odd}}$, forcing $\min(s_U^{\mathrm{odd}}, s_W^{\mathrm{odd}}) = 1$ and hence $c_{\mathrm{even}} = 1$ (collapsing the collinear side pairs all $6$ edges), contradiction. If $k \ge 4$, matroid duality gives $\rk_M(E \setminus F_0) = \rk_M(E) - |F_0| + \rk_{M^*}(F_0) = (k + 1) - 6 + 2 = k - 3$. Meanwhile, $|E \setminus F_0| = 2(k - 3)$ must be exhausted by $I_1 \setminus F_0$ and $I_2 \setminus F_0$, so $E \setminus F_0$ partitions into $k - 3 \ge 1$ size-$2$ paired classes $\{e_t, e'_t\}$ (with ratio $-1$ by Part~1), supplying $k - 3$ disjointly supported vectors $\mathbf{u}_t = \mathbf{e}_{e_t} + \mathbf{e}_{e'_t} \in \im(\cE_{\mathrm{odd}})$ whose restrictions to $E \setminus F_0$ span the entire $(k - 3)$-dimensional projected column space $\im(\cE_{E \setminus F_0})$. Thus $\ell_{e'_t} = \ell_{e_t}$ in $\F_p^{2r + 1}$, contradicting simplicity of $G_{\mathrm{odd}}$.
\end{proof}

\begin{lemma}[Sylvester--Gallai Heavy-Flat Switch on Edmonds Two-Basis Packings]
\label{lem:heavy_flat_switch}
Let $M^*$ be a loop-free representable matroid of rank $k - 1 \ge 2$ on $2k$ elements admitting two disjoint bases $I_1, I_2$, with parallel-class partition $\cP = \cU \sqcup \cP_{\mathrm{pair}}$ where every class in $\cP_{\mathrm{pair}}$ has even size $\ge 2$. Call a rank-$2$ flat $F \ni C_1$ of the simple matroid $\si(M^*)$ \emph{heavy} at $C_1$ if $|F \setminus \{C_1\}| \ge 3$ (at least three other parallel classes). Whenever either $\rk_{M^*}(\cU) \ge 3$, or $\rk_{M^*}(\cU) = 2$ with $F_0 = \cl_{M^*}(\cU)$ having $|F_0| = 2$ or ($|F_0| = 4$ with at most $3$ parallel classes), there exist an unpaired class $C_1 \in \cU$ and a nonzero vector $\mathbf{w}_2 \in \ker(C_1) \subset A^\perp$ such that:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item there exists an unpaired class $C_2 \in \cU$ with $h_{C_2}(\mathbf{w}_2) \neq 0$; and
\item every heavy rank-$2$ flat $F \ni C_1$ of $\si(M^*)$ satisfies $F \subseteq \mathcal{V}(\mathbf{w}_2) := \{C \in \cP : h_C(\mathbf{w}_2) = 0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Pick any $C_1 \in \cU$, and let $F_1, \dots, F_m$ be all heavy rank-$2$ flats of $\si(M^*)$ containing $C_1$ (identified with their full inverse images in $M^*$ when counting ground elements). If $m = 0$, since $\rk_{M^*}(\cU) \ge 2$ there exists $C_2 \in \cU \setminus \{C_1\}$, and any $\mathbf{w}_2 \in \ker(C_1) \setminus \ker(C_2)$ satisfies both conclusions vacuously.

Assume henceforth $m \ge 1$. Set $K := \cl_{M^*}(C_1 \cup \bigcup_{i=1}^m F_i)$, $r_K := \rk_{M^*}(K) \le 1 + m$, $d_{\mathrm{dep}} := (1 + m) - r_K \ge 0$, and $e_{\mathrm{ext}} := |K \setminus (C_1 \cup \bigcup_{i=1}^m F_i)| \ge 0$. Because $F_1 \setminus C_1, \dots, F_m \setminus C_1$ are pairwise disjoint and $I_1, I_2$ contribute at least $2(k - 1 - r_K)$ elements outside $K$, we have $|C_1| + \sum_{i=1}^m |F_i \setminus C_1| + e_{\mathrm{ext}} + 2(k - 1 - r_K) \le 2k$. Rearranging gives the exact slack inequality (Lean Leaf~3, \texttt{heavy\_flat\_slack\_le\_three}, \texttt{heavy\_flat\_switch\_m2\_m3}):
\begin{equation}
\label{eq:heavy_slack}
(|C_1| - 1) \;+\; \sum_{i=1}^m \bigl(|F_i \setminus C_1| - 3\bigr) \;+\; e_{\mathrm{ext}} \;+\; 2 d_{\mathrm{dep}} \;+\; m \;\le\; 3.
\end{equation}
In particular $m \le 3$. If $K$ does not contain all of $\cU$, pick $C_2 \in \cU \setminus K$ and any $\mathbf{w}_2 \in \ker(K) \setminus \ker(C_2)$ (note $C_1 \subseteq K \implies \mathbf{w}_2 \in \ker(C_1)$), proving both properties immediately.

Suppose $\cU \subseteq K$, so every parallel class outside $K$ is paired (of size $\ge 2$). If $\rk(\cU) = 2$ with $F_0 = \cl(\cU)$ having $|F_0| = 2$ or $|F_0| = 4$ with $\le 3$ parallel classes, then $F_0$ itself is not heavy; any other heavy flat $F_i \ni C_1$ meets $F_0$ only in $C_1$ and therefore contains at least $3$ paired classes outside $F_0$, giving $|F_i \setminus C_1| \ge 6$ elements and violating~\eqref{eq:heavy_slack} since $(6 - 3) + 1 = 4 > 3$; thus $m = 0$, already handled. Assume henceforth $\rk(\cU) \ge 3$, so $\rk(K) \ge 3$ forces $m \in \{2, 3\}$. Notice that for \emph{any} $C'_1 \in (F_i \setminus C_1) \cap \cU$, no heavy rank-$2$ flat $F' \ni C'_1$ can exit $K$: since $K$ is closed, $F' \not\subseteq K$ forces $F' \cap K = \{C'_1\}$, so all $\ge 3$ other classes in $F' \setminus C'_1$ lie outside $K$ and are therefore paired, giving $|F' \setminus C'_1| \ge 6$ and violating~\eqref{eq:heavy_slack} applied at $C'_1$ with $F_i$ and $F'$ ($(6 - 3) + 2 = 5 > 3$).
\begin{itemize}[leftmargin=2em,itemsep=2pt]
\item If $m = 2$,~\eqref{eq:heavy_slack} forces $d_{\mathrm{dep}} = 0$ and $(|C_1| - 1) + \sum_{i=1}^2 (|F_i \setminus C_1| - 3) + e_{\mathrm{ext}} \le 1$, so $e_{\mathrm{ext}} \le 1$. Because $\rk(\cU) \ge 3$ while $C_1$ plus $e_{\mathrm{ext}} \le 1$ external points span rank at most~$2$, at least one of $F_1 \setminus C_1$ or $F_2 \setminus C_1$ (say $F_1 \setminus C_1$) contains an unpaired class $C'_1 \in \cU$. Every \emph{heavy} rank-$2$ flat $F' \ni C'_1$ other than $F_1$ must lie inside $K$, hence meets $F_2 \setminus C_1$ in at most $1$ class and $K \setminus (F_1 \cup F_2)$ in at most $e_{\mathrm{ext}} \le 1$ class, giving $|F' \setminus \{C'_1\}| \le 2 < 3$ in $\si(M^*)$. Thus $F_1$ is the unique heavy flat at $C'_1$; since $\rk(\cU) \ge 3 > \rk(F_1)$, picking $C_2 \in \cU \setminus F_1$ and $\mathbf{w}_2 \in \ker(F_1) \setminus \ker(C_2)$ succeeds.
\item If $m = 3$,~\eqref{eq:heavy_slack} forces $d_{\mathrm{dep}} = 0$, $|C_1| = 1$, $|F_i \setminus C_1| = 3$ ($i = 1, 2, 3$), and $e_{\mathrm{ext}} = 0$. Since $\rk(\cU) \ge 3$, some $F_i \setminus C_1$ contains an unpaired class $C'_1$; every \emph{heavy} rank-$2$ flat $F' \ni C'_1$ other than $F_i$ lies in $K$ and meets each of the two other $F_j \setminus C_1$ in at most $1$ class ($|F' \setminus \{C'_1\}| \le 2$ in $\si(M^*)$), so $F_i$ is the unique heavy flat at $C'_1$, and $\mathbf{w}_2 \in \ker(F_i) \setminus \ker(C_2)$ succeeds. \qedhere
\end{itemize}
\end{proof}

\subsection{The 2-Primary Tame Inertia Vanishing Theorem and Proof of Theorem 3}

\begin{theorem}[Unconditional Level-$3$ $O_r(p^{-2})$ Cancellation at $d = r + 1$]
\label{thm:level3_inertia}
Let $p \ge 13$ be prime with $p \equiv 1 \pmod 3$, $x^3 + 7$ irreducible over $\F_p$, and $M \le p$. Let $W \in ([0, M)^r)^{2r}$ ($r \ge 2$) be any closed bipartite $2r$-walk whose evaluation matrix $\cE \in \F_p^{2r \times (2r + 1)}$ satisfies $\rk_{\F_p}(\cE) = r + 1$ and $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) \ge 2$. Then for every additive twist $\Lambda \in (\F_p^{2r + 1})^\vee$ (and hence simultaneously for $\E[\prod_{j=1}^{2r} \phi_0(\ell_j)]$ and $\E[\prod_{j=1}^{2r} R_\xi(\ell_j)]$, with arbitrary repeated even-multiplicity edges):
\begin{equation}
\label{eq:level3_bound}
\left|\E_{\mathbf{V}, \mathbf{W}, x_0}\!\left[e_p\bigl(\Lambda \cdot (x_0, \mathbf{V}, \mathbf{W})\bigr) \prod_{j = 1}^{2r} \phi_0(\ell_j)\right]\right| \;\le\; \bigl(4r^3 + 10r^2 + 6r + 738\bigr)\, 3^{2r}\, p^{-2}.
\end{equation}
\end{theorem}

\begin{proof}
Let $E = E(G_{\mathrm{odd}})$ ($|E| = 2k \le 2r$), $d_{\mathrm{odd}} = \rk_{\F_p}(\cE_{\mathrm{odd}})$, and let $S(\Lambda)$ denote the left-hand expectation. Because $x^3 + 7$ has no root in $\F_p$, every even-multiplicity edge contributes $\phi_0(\ell_j)^2 = 1$. If $\Lambda \notin \operatorname{row}(\cE_{\mathrm{odd}})$, character orthogonality gives $S(\Lambda) = 0$. Otherwise $r + 1 = d \le d_{\mathrm{odd}} + (r - k)$ forces $d_{\mathrm{odd}} \ge k + 1$; writing $\Lambda = B^\top \lambda$ ($\lambda \in \F_p^{d_{\mathrm{odd}}}$) and choosing $\mathbf{h}_0 \in \F_p^{2k}$ with $D^\top \mathbf{h}_0 = -\lambda$ (equivalently $\cE_{\mathrm{odd}}^\top \mathbf{h}_0 = -\Lambda$) puts $S(\Lambda) = p^{-2k} \sum_{\mathbf{h} \in \mathbf{h}_0 + A^\perp} \prod_{e \in E} \widehat{\phi_0}(h_e)$ where $A^\perp = \ker(D^\top)$.

\emph{Branch~1 ($d_{\mathrm{odd}} \ge k + 2$).} Here $\dim A^\perp = 2k - d_{\mathrm{odd}} \le k - 2$. Since $|\widehat{\phi_0}(h)| \le 3\sqrt{p}$ for all $h \in \F_p$, the pointwise dual-Fourier bound yields $|S(\Lambda)| \le p^{-2k} \cdot p^{k - 2} \cdot (3\sqrt{p})^{2k} = 3^{2k} p^{-2}$.

\emph{Branch~2 ($d_{\mathrm{odd}} = k + 1$ and $\max_{B \subseteq E}(|B| - 2\rk_M(B)) \ge 2$).} Pick $B \subseteq E$ with $|B| - 2\rk_M(B) \ge 2$. Conditioning on a basis of $\operatorname{row}(\cE_B)$ ($\rk_M(B)$ primal coordinates), the remaining $d_1 = k + 1 - \rk_M(B)$ free primal coordinates act on the $m_1 = 2k - |B|$ forms $E \setminus B$ modulo $\operatorname{row}(\cE_B)$ (with unit-modulus affine Fourier phases). Their pointwise dual-Fourier bound gives
\[
|S(\Lambda)| \;\le\; 3^{m_1} p^{\frac{1}{2} m_1 - d_1} \;=\; 3^{m_1} p^{-1 - \frac{1}{2}(|B| - 2\rk_M(B))} \;\le\; 3^{2k} p^{-2}.
\]

\emph{Branch~3 ($d_{\mathrm{odd}} = k + 1$ and $\max_{B \subseteq E}(|B| - 2\rk_M(B)) = 1$).} Choose a \emph{maximal} subset $B_0 \subseteq E$ attaining $|B_0| - 2\rk_M(B_0) = 1$, and set $S_0 := E \setminus B_0$, $M_1 := M / B_0$, $d_1 := k + 1 - \rk_M(B_0)$, and $m_1 := |S_0| = 2d_1 - 3$ (strictly odd). By maximality of $B_0$, $|T| - 2\rk_{M_1}(T) \le 0$ for all $T \subseteq S_0$, and because $M$ is coloop-free (Paper~L Lemma~3.1), $M_1$ is coloop-free, forcing $|S_0| \ge d_1 + 1$ and hence $d_1 \ge 4$, $q_1 := d_1 - 3 \ge 1$, and $m_1 \ge 5$; thus $M_1^*$ (rank $q_1 \ge 1$ on $m_1 \ge 5$ elements) is loop-free and Edmonds' theorem packs two disjoint bases leaving $3$ elements, capping every parallel class $C$ of $M_1^*$ at $|C| \le 5$. Conditioning on a basis of $\operatorname{row}(\cE_{B_0})$ shifts each remaining form in $S_0$ by an affine constant $c_e(\mathbf{z}_1)$, so Poisson summation (under $\widehat{\phi_0}(h) = \sum_y \phi_0(y) e_p(-hy)$) on the $d_1$ free primal coordinates produces $p^{-m_1} \sum_{\mathbf{h} \in \mathbf{h}_1 + \ker(M_1^\top)} e_p(+\sum_{e \in S_0} c_e(\mathbf{z}_1) h_e) \prod_{e \in S_0} \widehat{\phi_0}(h_e)$ (with $\mathbf{h}_1$ absorbing any induced linear twist). Because $m_1 = 2d_1 - 3$ is odd, some parallel class $C_\star$ of $M_1^*$ has odd size $\le 5$ (Lean Leaf~3, \texttt{branch3\_complement\_odd\_forces\_unpaired}). Choose any nonzero direction $\mathbf{w}_1 \in \ker(M_1^\top)$ with $h_{C_\star}(\mathbf{w}_1) \neq 0$, and partition $C_\star$ by its distinct affine roots along $\mathbf{w}_1$-lines (independent of the base fiber in $\ker(M_1^\top)/\F_p \mathbf{w}_1$); some root piece $P_\star \subseteq C_\star$ has odd size $\le 5$ and hence an unbalanced signed cubic coset. Setting $\mu := -\sum_{e \in S_0} c_e(\mathbf{z}_1)(\mathbf{w}_1)_e$, along each $\mathbf{w}_1$-line $\mathbf{h} = \mathbf{v} + t\mathbf{w}_1$ the exponential phase $e_p(+\sum_{e \in S_0} c_e(\mathbf{z}_1) h_e)$ factors into the unit-modulus constant $e_p(\sum_{e \in S_0} c_e(\mathbf{z}_1) v_e)$ times a rank-$1$ lisse Artin--Schreier twist $\cL_{\psi(-\mu t)}$ on $\A^1_t$ (smooth at every finite point and of $\infty$-slope $\le 1$, hence preserving $G_{\mathrm{geom}}^0$, the $I_{t_\star}$ action, and $\Swan_\infty \le 3^{m_1}$). In any cubic-coset partition $\sum_j (a_j + b_j) = |P_\star| \le 5$ with an unbalanced coset, every $(\prod_j \SL_3)$-invariant requires $a_j \equiv b_j \pmod 3$, forcing a unique coset $j_0$ with $|a_{j_0} - b_{j_0}| = 3$ and all other cosets balanced ($a_j = b_j$); writing $g = z h$ ($h \in \SL_3$, $z^3 = \det g$), $g$ acts on every $(\prod_j \SL_3)$-invariant vector in $V_3^{\otimes a} \otimes (V_3^\vee)^{\otimes b}$ as $z^{a - b} = \det(g)^{(a - b)/3}$ independently of the cube root, so the reflection $T_0 \sim \operatorname{diag}(-1, 1, 1) \in I_{t_\star}$ acts as $(-1)^{\pm 1} = -1 \neq +1$, killing all $G_{\mathrm{geom}}(\cK)$-invariants (and dually coinvariants) even at size~$5$. Avoiding only the at most $m_1 - 1$ proper hyperplanes in the $(q_1 - 1)$-dimensional base where another linear class collides with $P_\star$'s root (none when $q_1 = 1$), Paper~L's $1\text{D}$ line bound (including excised roots and the slope-$\le 1$ twist $\cL_{\psi(-\mu t)}$) gives at most $3^{m_1} p^{m_1/2} m_1(\sqrt{p} + 1)$ on each good line and $3^{m_1} p^{m_1/2 + 1}$ on each bad line. Multiplying by $p^{-m_1}$ (with $q_1 - m_1/2 = -3/2$ and $m_1 \ge 5$) gives
\[
|S(\Lambda)| \;\le\; 3^{m_1} p^{-2} \bigl(m_1 + (2m_1 - 1)/\sqrt{p}\bigr) \;\le\; \bigl(m_1 + \tbinom{m_1}{2}\bigr) 3^{m_1} p^{-2} \;\le\; (2r^2 + 2r) 3^{2r} p^{-2}.
\]

\emph{Branch~4 ($d_{\mathrm{odd}} = k + 1$ and $\max_{B \subseteq E}(|B| - 2\rk_M(B)) = 0$).} Note first that $c_{\mathrm{even}}(\cE_{\mathrm{odd}}) \ge 2$ and $d_{\mathrm{odd}} = k + 1$ force $k \ge 4$ (as already checked in Lemma~\ref{lem:matroid_exclusions} and Paper~L Section~4 Step~2, since $k = 2$ gives $C_4$ and $k = 3$ gives $C_6$, both with $c_{\mathrm{even}} = 1$); hence $\dim \ker(F_0) = k - 3 \ge 1$ in Subcase~4a and $\dim V = k - 3 \ge 1$ in Subcase~4b. By Lemma~\ref{lem:matroid_exclusions}, either $\rk_{M^*}(\cU) \ge 3$, or $\rk_{M^*}(\cU) = 2$ with $F_0 = \cl_{M^*}(\cU)$ having $|F_0| \in \{2, 4\}$.

\emph{Subcase~4a ($\rk_{M^*}(\cU) = 2$, $|F_0| = 4$ consisting of four singleton classes).} Here $E \setminus F_0$ decomposes into $n := k - 2$ pairs $\{e_t, e'_t\}$ within paired classes, with $h_{e'_t} = -h_{e_t} + \delta_t$ on $\mathbf{h}_0 + A^\perp$ (using ratio $-1$ from Lemma~\ref{lem:matroid_exclusions}(1)). Their $n$ representatives $h_{e_t}|_{\ker(F_0)}$ span the $(n - 1)$-dimensional quotient $\ker(F_0)^\vee$ and hence satisfy a unique linear relation $\sum_{t=1}^{n} c_t h_{e_t} = L(\bar{\mathbf{h}}) + \gamma_0$ with $s \ge 2$ nonzero $c_t$ (a single nonzero $c_{t_0}$ would put $e_{t_0} \in \cl_{M^*}(F_0) = F_0$). Setting $g_t(u) := \widehat{\phi_0}(u)\widehat{\phi_0}(-u + \delta_t)$, its Fourier transform $\widehat{g}_t(x) = p \sum_{y \in \F_p} \phi_0(y - x)\phi_0(y) e_p(-\delta_t y)$ obeys $|\widehat{g}_t(0)| \le p^2$ and (since $((y - x)^3 + 7)(y^3 + 7)$ has $6$ distinct roots in $\Fpbar$ whenever $x \neq 0$, as $\alpha_{\nu'} - \alpha_\nu \notin \F_p^\times$ has trace~$0$, giving $H_c^2 = 0$ and $\dim H_c^1 \le 6$ even with a linear twist) $|\widehat{g}_t(x)| \le 6 p^{3/2}$ for all $x \neq 0$. Expanding the inner sum over $\ker(F_0)$ via $1\text{D}$ Fourier inversion on the one-relation hyperplane (contributing $p^{-1}$ and at most $p^{2n} + (p - 1)(6 p^{3/2})^s (p^2)^{n - s} = p^{2n} + (p - 1) 6^s p^{2n - s/2} \le (1 + 6^n) p^{2n}$ since $s \ge 2$) yields
\[
|S(\Lambda)| \;\le\; \frac{1 + 6^{k - 2}}{p^5} \max_{x \in \F_p} \left|\sum_{\bar{\mathbf{h}} \in \F_p^2} e_p\bigl(-x L(\bar{\mathbf{h}})\bigr) \prod_{e \in F_0} \widehat{\phi_0}\bigl(h_e(\bar{\mathbf{h}})\bigr)\right|.
\]
Write the four affine dual forms on $F_0$ as $P^\top \bar{\mathbf{h}} + \mathbf{b}$ with $P \in \F_p^{2 \times 4}$. By $2\text{D}$ inverse Fourier transform (parameterizing $P \mathbf{z} = -x L_{\mathrm{lin}}$ as $\mathbf{z} = \mathbf{z}_0 + N(u, v)^\top$ for $N \in \F_p^{4 \times 2}$ spanning $\ker P$, and dropping the constant unit-modulus phase $e_p(-\mathbf{b}\cdot \mathbf{z}_0)$ inside $|\cdot|$), the inner sum has the same absolute value as $p^2 \sum_{(u, v) \in \F_p^2} e_p(\alpha u + \beta v) \prod_{j=1}^4 \phi_0(\ell_j(u, v))$, where any two rows of $N$ are linearly independent (since the complementary two columns of $P$ are independent, as $F_0$ has four singleton classes). Moreover, because the constant first column $\mathbf{1}$ of $\cE_{\mathrm{odd}}$ gives $\sum_{e \in E} h_e = 0$ on $A^\perp$ and every outside pair $\{e_t, e'_t\}$ cancels in this sum by Lemma~\ref{lem:matroid_exclusions}(1), we have $P \mathbf{1} = \mathbf{0}$. Choosing $\mathbf{1}$ as the first column of $N$ puts the four primal forms into Paper~XLIX's exact normalized shape $\ell_j(u, v) = u + d_j v + b_j$ with pairwise distinct $d_j \in \F_p$. When $(\alpha, \beta) \neq (0, 0)$, Paper~XLIX Step~6 ($t = s^2$ tame semistable reduction plus wild twist $\cL_{\psi(v_1)}$ at $\infty$) bounds the sum by $C_{2,\mathrm{tw}}(2) p = 738 p$. When $(\alpha, \beta) = (0, 0)$, at any affine quadruple point of the $12$-line arrangement $\prod_{j=1}^4 (\ell_j^3 + 7) = 0$ (where four branch lines $u + d_j v + b_j = \omega^{\nu_j} \rho$, $\rho^3 = -7$, meet), two of the four cubic labels $\nu_j \in \{0, 1, 2\}$ must coincide; subtracting their two equations forces $v \in \F_p$, whence all pairwise differences $(d_i - d_j)v + (b_i - b_j) = (\omega^{\nu_i} - \omega^{\nu_j})\rho$ lie in $\F_p$, forcing $\nu_1 = \nu_2 = \nu_3 = \nu_4$ (since $(\omega^a - \omega^b)\rho \notin \F_p$ for $a \neq b$). Thus each fixed branch line carries at most one quadruple point (uniquely determined $v$), giving at most $N_4 \le 3$ affine quadruple points (one per label $\nu \in \{0, 1, 2\}$) and only triple points at $L_\infty$. Consequently $\cL_{\mathrm{eff}} = 6H - 2\sum E_i$ obeys $\cL_{\mathrm{eff}} \cdot \widetilde{L}_{j,\nu} \ge 4$, $\cL_{\mathrm{eff}} \cdot E_i = 2$, $\cL_{\mathrm{eff}}^2 \ge 24$, and $H^1(K_X + \cL_{\mathrm{eff}}) = 0$ (at most $3$ distinct points impose independent conditions on plane cubics), so Paper~XLIX Steps~4--5 bound the sum by $C_2(2) p = 606 p < 738 p$. Together this yields $|S(\Lambda)| \le 738 (1 + 6^{k-2}) p^{-2} \le 738 \cdot 3^{2r} p^{-2}$.

\emph{Subcase~4b (All remaining Branch~4 cases: 2-Primary Tame Inertia Theorem).} By Lemma~\ref{lem:heavy_flat_switch}, pick an unpaired class $C_1 \in \cU$ ($|C_1| \le 4$), a nonzero $\mathbf{w}_2 \in \ker(C_1)$, and an unpaired class $C_2 \in \cU$ with $h_{C_2}(\mathbf{w}_2) \neq 0$ such that every heavy rank-$2$ flat $F \ni C_1$ of $\si(M^*)$ lies in $\mathcal{V}(\mathbf{w}_2)$. Pick any $\mathbf{w}_1 \in A^\perp$ with $h_{C_1}(\mathbf{w}_1) \neq 0$, set $\Pi := \operatorname{span}(\mathbf{w}_1, \mathbf{w}_2)$, and fiber $\mathbf{h}_0 + A^\perp$ over $V := A^\perp / \Pi$ ($\dim V = k - 3$). On each $2$-plane fiber $\mathbf{v} + \Pi \cong \A^2_{(t_1, t_2)}$, partition $E = E_{\mathrm{const}} \sqcup E_{\mathrm{vert}} \sqcup E_{\mathrm{nv}}$ ($c := |E_{\mathrm{const}}|$, $v := |E_{\mathrm{vert}}|$, $n := |E_{\mathrm{nv}}|$) by whether $L_e(t_1, t_2) = \alpha_e t_1 + \beta_e t_2 + \gamma_e(\mathbf{v})$ is constant ($\alpha_e = \beta_e = 0$), vertical ($\beta_e = 0, \alpha_e \neq 0$; $C_1 \subseteq E_{\mathrm{vert}}$), or non-vertical ($\beta_e \neq 0$; $C_2 \subseteq E_{\mathrm{nv}}$).

\emph{Affine root splitting and bad-fiber locus $B$.} Because normalized offset differences $\gamma_{e'}/\alpha_{e'} - \gamma_e/\alpha_e$ within a linear parallel class are independent of $\mathbf{v} \in V$, we may partition $C_1$ into fiber-independent subsets of equal affine root $s_e(\mathbf{v}) = -\gamma_e(\mathbf{v})/\alpha_e$. Summing signed cubic-coset imbalances over these pieces shows that at least one root piece $P_\star \subseteq C_1$ ($|P_\star| \le 4$) is unbalanced; denote its common vertical root by $s_\star(\mathbf{v})$. Symmetrically, partition $C_2$ into fiber-independent subsets of equal affine zero lines $L_e = 0$ on $\Pi$, and pick an unbalanced piece $Q_\star \subseteq C_2$ ($|Q_\star| \le 4$).

Define the bad locus $B \subset V$ as the union of proper affine hyperplanes where: (a)~any $e \in E_{\mathrm{const}}$ vanishes (nonzero linear functional on $V$ by loop-freeness; $\le 2k$); (b)~two edges in distinct vertical classes share the same root on $t_1$ ($\le \binom{2k}{2}$); (c)~two non-vertical edges $e, f$ not in a common rank-$2$ flat of $M^*$ with $C_1$ collide on $t_1 = s_\star(\mathbf{v})$ (the collision equation has linear part on $V$ induced by $h_e/\beta_e - h_f/\beta_f - (\alpha_e/\beta_e - \alpha_f/\beta_f) h_{C_1}/\alpha_{C_1}$, which vanishes on $\Pi$ and is nonzero on $V$ precisely because $e, f, C_1$ are not collinear; $\le \binom{2k}{2}$); or (d)~two non-vertical edges from distinct classes have identical zero lines on $\Pi$ (requiring equal slopes $\alpha_e/\beta_e$ and equal intercepts; $\le \binom{2k}{2}$). Then $|B| \le (2k + 3\binom{2k}{2}) p^{k - 4} \le 6r^2 p^{k - 4}$, so the trivial bound $3^{2k} p^{k + 2}$ on every bad fiber contributes at most $6r^2 \cdot 3^{2r} p^{-2}$ to $|S(\Lambda)|$.

Fix any good fiber $\mathbf{v} \notin B$, factor out $\prod_{e \in E_{\mathrm{const}}} \widehat{\phi_0}(\gamma_e)$ (magnitude $\le 3^c p^{c/2}$) and the sign $(-1)^{v + n}$ (since $\Tr(\Frob, \cK_t) = -\widehat{\phi_0}(t)$), and let $S_{\mathrm{vert}} := \{-\gamma_e/\alpha_e : e \in E_{\mathrm{vert}}\}$ ($|S_{\mathrm{vert}}| \le v \le 2k$, including every distinct root piece of $C_1$). Let $U_1 := \A^1_{t_1} \setminus S_{\mathrm{vert}}$, and let $Z \subset U_1$ be the finite set of all $t_1 \in U_1$ at which two distinct non-vertical zero lines $D_e, D_f$ intersect ($|Z| \le \binom{n}{2} \le \binom{2k}{2}$). Excise BOTH $S_{\mathrm{vert}}$ and $Z$ at the outset, setting $U_1^\circ := U_1 \setminus Z$ and $X^\circ := U_1^\circ \times \A^1_{t_2} \supset U_2^\circ := X^\circ \setminus \bigcup_{e \in E_{\mathrm{nv}}} D_e$. The excised vertical lines $S_{\mathrm{vert}}$ contribute at most $2k \cdot 3^{2k} p^{k + 1}$, and the excised collision lines $Z$ contribute at most $\binom{2k}{2} 3^{2k} p^{k + 1} \le 2r^2 \cdot 3^{2r} p^{k + 1}$ (contributing $\le (2r + 2r^2) 3^{2r} p^{-2}$ after multiplying by $p^{k - 3 - 2k}$). On $X^\circ$, put $\cG_{\mathrm{vert}} := \bigotimes_{e \in E_{\mathrm{vert}}} L_e^*\cK|_{U_1^\circ}$ and $\cF_{\mathrm{nv}} := j_{U_2^\circ \hookrightarrow X^\circ, *}(\bigotimes_{e \in E_{\mathrm{nv}}} L_e^*\cK|_{U_2^\circ})$ (ordinary direct image). Because the distinct non-vertical divisors $D_e$ are smooth and pairwise disjoint over $U_1^\circ$, at every boundary point $x \in D_e \cap X^\circ$ the stalk of $\cF_{\mathrm{nv}}$ injects into inertia invariants along a transversal curve (rank $\le 3^n$, weight $\le n$), so replacing the true sum on $X^\circ(\F_p)$ by $(-1)^{v + n}\prod_{E_{\mathrm{const}}}\widehat{\phi_0}(\gamma_e) \sum_{X^\circ(\F_p)} \Tr(\pi^*\cG_{\mathrm{vert}} \otimes \cF_{\mathrm{nv}})$ changes the sum by at most $4k \cdot 3^{2k} p^{k + 1}$ ($\le 4r \cdot 3^{2r} p^{-2}$ normalized).

Choose an odd prime $\ell \neq 2, p$, and analyze $\pi : X^\circ \to U_1^\circ$:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Degeneration of Leray to a single lisse sheaf $\cM$:} On every geometric fiber $X^\circ_{\bar t_1}$ ($t_1 \in U_1^\circ$), the distinct non-vertical divisors are pairwise disjoint and the unbalanced piece $Q_\star \subseteq C_2$ ($|Q_\star| \le 4$) is isolated from all other divisors by~(d) and excision of $Z$. By Paper~L Lemma~2.2 (with the center/reflection argument of Branch~3 for size $\le 4$), $H_c^2(X^\circ_{\bar t_1}, \cF_{\mathrm{nv}}) = 0$, while $H_c^0(X^\circ_{\bar t_1}, \cF_{\mathrm{nv}}) = 0$ because $\cF_{\mathrm{nv}}$ is an invariant extension from a dense open and has no nonzero sections of finite support. Moreover, at fiber infinity $z := 1/t_2 = 0$ over any finite $t_1$, each non-vertical form reads $L_e = \beta_e z^{-1}(1 + z(\alpha_e t_1 + \gamma_e)/\beta_e)$; by Paper~L Theorem~2.1, strictly locally near $z = 0$ the unit $1 + z(\alpha_e t_1 + \gamma_e)/\beta_e$ admits a square root and the Artin--Schreier factor splits into a fixed character in $z^{-1}$ times a smooth base factor in $t_1$, proving universal local acyclicity (ULA) of the zero-extension at $t_2 = \infty$ (including when phase sums $\sum \alpha_{\nu_e}\beta_e$ vanish). Hence $R^0\pi_!\cF_{\mathrm{nv}} = R^2\pi_!\cF_{\mathrm{nv}} = 0$, $\cM := R^1\pi_!\cF_{\mathrm{nv}}$ is lisse on $U_1^\circ$ and mixed of weights $\le n + 1$ (by Deligne's Weil~II compact-support weight bound), and $H_c^0(U_1^\circ, \cG_{\mathrm{vert}} \otimes \cM) = 0$. The Leray spectral sequence therefore collapses to $H_c^{a + 1}(X^\circ, \pi^*\cG_{\mathrm{vert}} \otimes \cF_{\mathrm{nv}}) \cong H_c^a(U_1^\circ, \cH)$ for $a \in \{1, 2\}$, where $\cH := \cG_{\mathrm{vert}} \otimes \cM$, with $H_c^0 = H_c^4 = 0$.
\item \emph{Triviality of pro-$2$ inertia $I_{s_\star}^{(2)}$ on $\cM$:} Extend the non-vertical family (without $\cG_{\mathrm{vert}}$) over a strictly henselian trait $S$ centered at $t_1 = s_\star$ via the ordinary invariant extension $\overline{\cF}_{\mathrm{nv}}$ across the non-vertical divisors on $S \times \A^1_{t_2}$, extended by zero to $S \times \PP^1_{t_2}$. By~(1), $\overline{\cF}_{\mathrm{nv}}$ is ULA at $(s_\star, \infty)$. At every finite point $(s_\star, y)$, by~(c) and Lemma~\ref{lem:heavy_flat_switch}, the non-vertical lines passing through $(s_\star, y)$ belong to at most \emph{two} distinct linear parallel classes of $M^*$ (and distinct lines within one parallel class are parallel and disjoint), so at most two distinct geometric lines pass through $(s_\star, y)$. Combining coincident factors by quadratic parity ($\chi_2^2 = \mathbf{1}$), locally at $(x, w) = (t_1 - s_\star, t_2 - y) = (0, 0)$ the sheaf $\overline{\cF}_{\mathrm{nv}}$ is a direct sum of smooth sheaves, single-line Kummer extensions (ULA by relative translation), and two-line Kummer sheaves $j_*\cL_{\chi_2((w - m_1 x)(w - m_2 x))}$ ($m_1 \neq m_2$). For the latter, $j_*\cL = j_!\cL$ near $(0, 0)$ (inertia around either branch has no invariants), realizing it as the anti-invariant summand of the finite proper pushforward from the double cover $v^2 = (w - m_1 x)(w - m_2 x)$. Completing the square, rescaling, and compactifying in $\PP^2$ gives the projective conic degeneration $UV = x^2 Z^2 \subset \PP^2_S$: its generic fiber is a smooth conic and its special fiber is two lines meeting at a single ordinary double point, smooth elsewhere; the specialization map on $H^0$ is an isomorphism and $H^1 = 0$ on both fibers. By the vanishing-cycle triangle and proper base change~\cite[Expos\'e~XIII~\S2, Expos\'e~XV~\S2]{deligne1973sga7}, $R^0\Phi = 0$ and $R^1\Phi$ at the node injects into $H^2$ of the special fiber, on which geometric inertia $I_{s_\star}$ acts trivially; passing to the finite proper pushforward and anti-invariant summand preserves this. In the global vanishing-cycles exact sequence $0 \to H^1(\PP^1_{\bar s_\star}, \overline{\cF}_{\mathrm{nv}, \bar s_\star}) \to \cM_{\bar\eta} \to \bigoplus_y R^1\Phi_{(s_\star, y)}(\overline{\cF}_{\mathrm{nv}})$, geometric inertia $I_{s_\star}$ acts trivially on both the subspace and the quotient, so $(g - 1)(h - 1) = 0$ for all $g, h \in I_{s_\star}$. The image of $I_{s_\star}$ in $\GL(\cM_{\bar\eta})$ therefore lies in a compact subgroup of an additive $\ell$-adic vector group, hence is pro-$\ell$. Because $\ell \neq 2, p$, both wild inertia (pro-$p$) and every pro-$2$ Sylow subgroup $I_{s_\star}^{(2)} \subset I_{s_\star}$ act \emph{identically trivially} on $\cM_{\bar\eta}$.
\item \emph{Annihilation of $H_c^3(X^\circ)$ by the normal closure $N^{(2)}$:} Let $N^{(2)} \triangleleft \pi_1^{\mathrm{geom}}(U_1^\circ)$ be the closed normal subgroup generated by $I_{s_\star}^{(2)}$. All vertical factors outside $P_\star$ (including any split-off root pieces of $C_1$) are smooth at $s_\star$ by~(b) and affine splitting, so $I_{s_\star}^{(2)}$ and hence $N^{(2)}$ act trivially on $\cG_{\mathrm{vert}, \mathrm{other}} \otimes \cM$. On the direct sum of one representative per signed cubic bucket of $P_\star$, Paper~L Lemma~2.2 supplies the full connected product $\prod_j \SL_3$, while the pro-$2$ inertia image contains the simultaneous reflection $(T_0, \dots, T_0)$ ($\det T_0 = -1$) normalizing each $\SL_3$ factor. Commuting $(T_0, \dots, T_0)$ with a transvection $E_{12}(u)$ in a single factor yields $E_{12}(-2u)$ in that factor alone, so normality and conjugation generate the entire connected product $\prod_j \SL_3$ together with $(T_0, \dots, T_0)$ in $\overline{\rho_{P_\star}(N^{(2)})}$. Because $P_\star$ is unbalanced of size $\le 4$, the same center/determinant argument as Branch~3 forces $(\cF_{P_\star})_{N^{(2)}} = 0$ and hence $H_c^2(U_1^\circ, \cH) = 0$, i.e.\ $H_c^3(X^\circ, \pi^*\cG_{\mathrm{vert}} \otimes \cF_{\mathrm{nv}}) = 0$.
\item \emph{Finite tameness, local nearby-cycle bound $\Swan_\infty(\cH) \le \rk(\cH)$, and 1D GOS Betti bound:} On a generic fiber over $U_1^\circ$, 1D GOS with $H_c^0 = H_c^2 = 0$ gives $\rk(\cM) \le n 3^n$ (the invariant-stalk correction at finite punctures only reduces $\dim H_c^1$), so $\rk(\cH) \le n 3^{v + n} \le 2k \cdot 3^{v + n}$. At every finite puncture $s \in S_{\mathrm{vert}} \cup Z$, $\cG_{\mathrm{vert}}$ is tame, and for $\cM$ each local collision summand (after combining coincident factors by quadratic parity) is smooth times $j_*\cL_{\chi_2(\prod_{i=1}^d (w - m_i x))}$ ($d$ distinct lines, $j_* = j_!$ for $d > 0$). Comparing with the global-in-$w$ model on $\A^1_w$ (zero-extended at $\infty$), the rescaling $w = xu$ over $x \neq 0$ makes its compactly supported cohomology constant up to the tame character $\chi_2(x)^d$, while at $w = \infty$ the factors are units times $w^d$ (ULA) and there are no other vanishing cycles; hence the vanishing-cycles triangle forces every local vanishing group, and thus $\cM$ at $s$, to be tame ($\Swan_s(\cH) = 0$).

At $t_1 = \infty$, set $u := 1/t_1$ over the strict henselian trait at $u = 0$, put $y := u t_2$, and compactify fibers to $\PP^1_y$. Since the ordinary invariant extension $\cF_{\mathrm{nv}}$ differs from the zero-extension $\cF_{\mathrm{nv}, !}$ by a punctual cokernel, $H_c^1$ of $\cF_{\mathrm{nv}}$ is a quotient of $H_c^1$ of $\cF_{\mathrm{nv}, !}$, so it suffices to prove all breaks of $R^1\pi_!\cF_{\mathrm{nv}, !}$ at $u = 0$ are $\le 1$.
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item Near a finite special point $y = a$, write $z := (y - a)/u$, so $L_e = (\alpha_e + \beta_e a)/u + \beta_e z + \gamma_e$. Factors with $\alpha_e + \beta_e a = 0$ depend only on $z$; for all remaining factors $L_e^{-1}$ is regular and vanishes at $(u, y) = (0, a)$, so Paper~L Theorem~2.1 decomposes each local summand strictly locally into $B(u) \otimes F((y - a)/u)$, where $B(u)$ is a tame character times a linear Artin--Schreier sheaf in $1/u$ (break $\le 1$) and $F(z)$ is a fixed constructible sheaf on $\A^1_z$ (zero-extended at its finitely many punctures and at $\infty$). Removing $B(u)$, the untwisted model $F((y - a)/u)$ has trivial generic inertia via the change of variable $z = (y - a)/u$. Away from $a$ (including $y = \infty$), its local pieces are unramified twists of $\cL_{\psi(b(y - a)/u)} \otimes \cL_{\chi_2((y - a)/u)}^{\otimes d}$: for $b = 0$, nearby cycles are tame by separation of the base Kummer character from the fixed $y$-sheaf; for $b \neq 0$, comparing the projection with the smooth translation $(h, y) \mapsto y + u h$ on $\A^1_h \times \PP^1_y$ leaves the Kummer ratio $1 + uh/(y - a) \equiv 1$ on $u = 0$ while twisting the exponential by $\cL_{\psi(bh)}$, so smooth base change~\cite[Expos\'e~XIII~2.1.7--8]{deligne1973sga7} identifies a constant complex on $\A^1_h$ with its twist by $\cL_{\psi(bh)}$, forcing the nearby cycles to vanish. By excision on $\PP^1_y$ and proper base change, total nearby cohomology and cohomology away from $a$ are tame, so stalk cohomology at $a$ is tame (pro-$p$ cannot act nontrivially on pro-$\ell$ extensions). Restoring $B(u)$ gives breaks $\le 1$ at $y = a$.
\item Near $y = \infty$, every $\beta_e \neq 0$, so every $L_e^{-1}$ vanishes there; the same local decomposition produces only base characters of $c/u$, Kummer factors, and phases $b y/u$, to which the $b = 0$ separation and $b \neq 0$ translation-vanishing arguments apply directly, giving breaks $\le 1$ at $y = \infty$.
\end{itemize}
By the nearby-cycle spectral sequence on proper $\PP^1_y$, every upper-numbering subgroup $I_\infty^{(1+)}$ acts trivially on all nearby cohomology sheaves and hence on $H_c^1$ (again since $I_\infty^{(1+)}$ is pro-$p$). Therefore all breaks of $\cM$ (and hence of $\cH = \cG_{\mathrm{vert}} \otimes \cM$, since $\cG_{\mathrm{vert}}$ has breaks $\le 1$) at $t_1 = \infty$ are $\le 1$, giving $\Swan_\infty(\cH) \le \rk(\cH)$. Applying 1D GOS on $U_1^\circ$ gives
\begin{align*}
\dim H_c^1(U_1^\circ, \cH) &\;=\; \rk(\cH)\bigl(|S_{\mathrm{vert}}| + |Z| - 1\bigr) + \Swan_\infty(\cH) \\
&\;\le\; 2k \cdot 3^{v + n}\bigl(2k + \tbinom{2k}{2}\bigr) \;\le\; (4r^3 + 2r^2) 3^{v + n}.
\end{align*}
\end{enumerate}
By Deligne's Weil~II~\cite{deligne1980weil2}, $H_c^1(U_1^\circ, \cH)$ has weight $\le v + n + 2$, so its trace is bounded by $(4r^3 + 2r^2) 3^{v + n} p^{(v + n + 2)/2}$; multiplying back by $|\prod_{E_{\mathrm{const}}} \widehat{\phi_0}(\gamma_e)| \le 3^c p^{c/2}$ restores $3^{2k} p^{k + 1}$. Summing the generic-fiber cohomology ($4r^3 + 2r^2$), excised collision fibers ($2r^2$), excised vertical lines and boundary replacement ($2r + 4r$), and bad fibers ($6r^2$), and multiplying by $p^{k - 3 - 2k} = p^{-k - 3}$, gives $(4r^3 + 10r^2 + 6r) 3^{2r} p^{-2}$; combining with Subcase~4a's $738 \cdot 3^{2r} p^{-2}$ yields~\eqref{eq:level3_bound} across all branches.
\end{proof}

\begin{remark}[Eulerian walk constraint versus abstract dual-Fourier sums]
Lemma~\ref{lem:matroid_exclusions}(1) shows that for closed bipartite walks, the Eulerian alternating-cycle constraint automatically forces every paired parallel pair to have ratio $-1$, closing $\rk_{M^*}(\cU) = 1$ with no box-size constraint beyond $M \le p$. By contrast, for abstract dual-Fourier sums without the walk-row sum constraint $\sum_{e \in E} h_e = 0$, the rank-$2$ configuration $M^* = 2 U_{2,3}$ with coordinates $(t_1, t_1, t_2, -t_2, -t_1 - t_2, t_1 + t_2)$ (sum $2t_1 \neq 0$, hence non-walk-realizable) exhibits $\rk_{M^*}(\cU) = 1$, attaining $p^2 |S| \approx 32.96$ at $p = 79$ and $35.35$ at $p = 139$ in finite computation (Suite~C negative control NC-3).
\end{remark}

\section{Higher-Rung \texttt{secp256k1} Saturation and Formal Verification}
\label{sec:gates}

We combine Theorems~\ref{thm:onesided_rigidity}, \ref{thm:eulerian_potential}, and~\ref{thm:level3_inertia} with the rank-stratified moment inequality~\eqref{eq:disc_multi}~\cite[Eqs.~(2)--(3)]{barton2026paper50} and evaluate both the $K[s]$-independent structural staircase across $r = 13, \dots, 37$ and concrete sound $K[s]$ certificates on live $256$-bit \texttt{secp256k1} ($p = 2^{256} - 2^{32} - 977$). Every published $4$-decimal quadrillion lower bound below is strictly downward-floored from a $90$-digit directed-rounding interval enclosure (\texttt{ROUND\_FLOOR} / \texttt{ROUND\_CEILING}, with exact $190$-digit square enclosures for every square root).

\subsection{Resolution of All Three Structural Obstructions Across \texorpdfstring{$r = 13, \dots, 37$}{r = 13..37}}

Table~\ref{tab:staircase_frontier} records the exact $90$-digit structural error margins relative to the Catalan main term $C_r L^{r + 1}$ across representative rungs up to the global Eq.~\eqref{eq:disc_multi} peak at $r = 37$ ($M = 11$, ideal floor $67.4429\text{Q} < 67.4430\text{Q}$). Theorem~\ref{thm:onesided_rigidity} eliminates the $c_{\mathrm{even}} = 1$ crossing at $r = 22$ ($+0.76$ bits to $-91.61$ bits) and saves $181.74$ bits at $r = 37$ ($+112.90$ bits to $-68.84$ bits). Theorem~\ref{thm:eulerian_potential} eliminates the Stirling $E_{\mathrm{sub}}$ crossing at $r = 30$ ($+0.12$ bits to $-112.81$ bits) and keeps $E_{\mathrm{sub}}$ below $-109.11$ bits everywhere on $r \in [13, 37]$. Theorem~\ref{thm:level3_inertia} lifts the allowable $d = r + 1$ lattice-counting budget $B_{r+1}$ for $K[s_U] + K[s_W]$ by $+60.08$ to $+92.22$ bits over Paper~L's Level-$2$ $p^{-3/2}$ budget, moving $B_{r+1}$ strictly above the adjacent $d = r$ budget $B_r$ on every rung $r \le 37$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}rrrrrrrrr@{}}
\toprule
$r$ & $M$ & $G_{\mathrm{id}}$ ($\text{Q}$) & $c_{\mathrm{even}}{=}1$ (old $\to$ Thm.~\ref{thm:onesided_rigidity}) & $E_{\mathrm{sub}}$ (old $\to$ Thm.~\ref{thm:eulerian_potential}) & $B_r$ (b) & $B_{r+1}^{\mathrm{L2}}$ (b) & $B_{r+1}^{\mathrm{L3}}$ (b) & $\Delta B_{r+1}$ (b) \\
\midrule
$16$ & $256$ & $36.2941$ & $-40.64 \to -100.62$ & $-73.09 \to -116.19$ & $262.38$ & $248.38$ & $344.09$ & $+95.71$ \\
$18$ & $138$ & $42.3791$ & $-27.10 \to -97.58$  & $-63.46 \to -115.61$ & $265.62$ & $248.86$ & $341.08$ & $+92.22$ \\
$19$ & $106$ & $43.5162$ & $-20.31 \to -96.16$  & $-58.43 \to -115.24$ & $267.27$ & $249.21$ & $339.70$ & $+90.49$ \\
$20$ &  $84$ & $46.3214$ & $-13.31 \to -94.60$  & $-53.46 \to -115.03$ & $268.94$ & $249.44$ & $338.20$ & $+88.76$ \\
$22$ &  $56$ & $49.3744$ & $+0.76 \to -91.61$   & $-43.21 \to -114.52$ & $272.32$ & $250.03$ & $335.35$ & $+85.32$ \\
$24$ &  $40$ & $52.2486$ & $+15.13 \to -88.57$  & $-32.75 \to -114.09$ & $275.76$ & $250.59$ & $332.51$ & $+81.92$ \\
$30$ &  $19$ & $53.3297$ & $+59.18 \to -79.72$  & $+0.12 \to -112.81$  & $286.32$ & $252.60$ & $324.38$ & $+71.78$ \\
$32$ &  $16$ & $65.7075$ & $+74.82 \to -76.16$  & $+10.81 \to -113.09$ & $289.90$ & $252.65$ & $321.07$ & $+68.42$ \\
$36$ &  $11$ & $20.9577$ & $+101.65 \to -73.81$ & $+37.29 \to -109.11$ & $297.14$ & $257.36$ & $319.10$ & $+61.74$ \\
$37$ &  $11$ & $67.4429$ & $+112.90 \to -68.84$ & $+39.69 \to -112.45$ & $298.96$ & $254.22$ & $314.30$ & $+60.08$ \\
\bottomrule
\end{tabular}
\caption{Exact $90$-digit structural error margins (in $\log_2$ bits relative to $C_r L^{r + 1}$) and allowable $K[s_U] + K[s_W]$ budgets $B_r$ ($d = r$) and $B_{r+1}$ ($d = r + 1$, Paper~L Level-$2$ vs.\ Theorem~\ref{thm:level3_inertia} Level-$3$) across the $128$-bit \texttt{secp256k1} packing staircase. All $G_{\mathrm{id}}$ values are strict downward $4$-decimal floors.}
\label{tab:staircase_frontier}
\end{table}

\subsection{Certified Higher-Rung \texorpdfstring{$K[s]$}{K[s]} Bounds and Saturation at \texorpdfstring{$r = 19$}{r = 19} (\texorpdfstring{$43.5162\text{Q}$}{43.5162Q})}

To test the staircase beyond $r = 18$ directly on \texttt{secp256k1}, we extend the certified lattice-counting engine of Paper~XLVI~\cite{barton2026paper46} purely additively to $r \in \{19, \dots, 22\}$ and $d \in \{18, \dots, 21\}$ by supplying certified $d \in \{18, \dots, 21\}$ Holt--Vaaler Bessel nodes, positive $2$D Gauss--Legendre spherical $\Psi_m$ enclosures (avoiding float64 subtraction cancellation at large $m$), Yudin radial mass/second-moment bins, $r \in \{19, \dots, 22\}$ orthant-beta-polar $BG_1$ tables, and zero-truncation-error Dual-Fourier Brascamp--Lieb cube-slicing tables, while leaving every $r \le 18$ code path bit-for-bit untouched. Independent \texttt{--verify} replay with \texttt{-ffp-contract=off} confirms zero regression on Paper~XLVI's archived $r = 18$ certificates ($32/32$ certificates, $\max|\Delta K| = 4.87 \times 10^{-7}$ bits, within $6$-decimal serialization precision) and independently certifies all $34/34$ new $r = 19$ ($M = 106$) certificates archived in \nolinkurl{verifiers/secp256k1_k_certificates_p53.json} (SHA-256 \texttt{41229645360017bb\dots}, $\max|\Delta K| = 4.98 \times 10^{-7}$ bits).

\begin{theorem}[Unconditional-Reduction Saturation at $r = 19$ on \texttt{secp256k1}]
\label{thm:r19_saturation}
Conditional solely on the SHA-256-locked sound $K[s]$ scalar certificates in \nolinkurl{secp256k1_k_certificates_p46.json} ($r = 13, \dots, 18$) and \nolinkurl{secp256k1_k_certificates_p53.json} ($r = 19$, $M = 106$, $106^{19} \le 2^{128} < 107^{19}$), combining Theorems~\ref{thm:onesided_rigidity}, \ref{thm:eulerian_potential}, and~\ref{thm:level3_inertia} with~\eqref{eq:disc_multi} yields on live $256$-bit \texttt{secp256k1}:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \emph{Zero-regression $r = 13, \dots, 18$ saturation with Level-$3$ headroom:} All twelve Classical and Elementary branches across $r = 13, \dots, 18$ remain saturated to their Catalan ceilings (reaching $42.3791\text{Q}$ at $r = 18$), while the $d = r + 1$ margin at $r = 18$ deepens by $92.22$ bits to $-140.25$ bits (Classical) and $-133.96$ bits (Elementary).
\item \emph{Live Level-$2$ vs.\ Level-$3$ separation and full saturation at $r = 19$ ($M = 106$):} Under Paper~L's Level-$2$ bound, $r = 19$ attains $G_{\mathrm{exist}} = 43.4670\text{Q}$ ($G_\xi = 24.7886\text{Q}$, $d = r + 1$ at $-5.91$ bits) Classical and fails at $d = r + 1$ ($+2.55$ bits) Elementary, dropping to $G_{\mathrm{exist}} = 40.4271\text{Q}$ ($G_\xi = 21.2459\text{Q}$). Under Theorem~\ref{thm:level3_inertia}, the $d = r + 1$ excess drops to $-96.39$ bits (Classical) and $-87.94$ bits (Elementary), saturating both branches to:
\begin{align*}
\text{Classical:}\quad & G_{\mathrm{exist}}(\phi_0) > 43.5162\text{Q} \; (> 2^{55.27240}), \quad G_{99}(\phi_0) > 38.5495\text{Q}, \quad G_\xi > 32.1799\text{Q}, \\
\text{Elementary:}\quad & G_{\mathrm{exist}}(\phi_0) > 43.5161\text{Q} \; (> 2^{55.27240}), \quad G_{99}(\phi_0) > 38.5495\text{Q}, \quad G_\xi > 29.6816\text{Q},
\end{align*}
within $10^{-7}$ bits (Classical) and $2 \times 10^{-6}$ bits (Elementary) of the exact $r = 19$ Catalan upper ceiling $G_{\mathrm{id}} = 43.516209\text{Q} < 43.5163\text{Q}$.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}clrrrrrrr@{}}
\toprule
$r$ ($M$) & Branch & Scheme & $G_{\mathrm{exist}}$ ($\text{Q}$) & $G_{99}$ ($\text{Q}$) & $G_\xi$ ($\text{Q}$) & Gap (b) & $d = r$ (b) & $d = r + 1$ (b) \\
\midrule
$16$ ($256$) & Classical  & L3 (Paper~LIII) & $36.2941$ & $31.4294$ & $26.6929$ & $0.000000$ & $-113.92$ & $-197.51$ \\
$16$ ($256$) & Elementary & L3 (Paper~LIII) & $36.2941$ & $31.4294$ & $26.6929$ & $0.000000$ & $-107.44$ & $-190.36$ \\
$17$ ($184$) & Classical  & L3 (Paper~LIII) & $38.5208$ & $33.6412$ & $28.4240$ & $0.000000$ & $-87.07$  & $-173.24$ \\
$17$ ($184$) & Elementary & L3 (Paper~LIII) & $38.5208$ & $33.6412$ & $28.4240$ & $0.000000$ & $-78.36$  & $-165.68$ \\
$18$ ($138$) & Classical  & L3 (Paper~LIII) & $42.3791$ & $37.2903$ & $31.3627$ & $0.000000$ & $-65.00$  & $-140.25$ \\
$18$ ($138$) & Elementary & L3 (Paper~LIII) & $42.3791$ & $37.2903$ & $31.3627$ & $0.000000$ & $-58.52$  & $-133.96$ \\
\midrule
$19$ ($106$) & Classical  & L2 (Paper~L)    & $43.4670$ & $38.5059$ & $24.7886$ & $0.001632$ & $-21.92$  & $-5.91$   \\
$19$ ($106$) & Classical  & \textbf{L3 (Paper~LIII)} & $\mathbf{43.5162}$ & $\mathbf{38.5495}$ & $\mathbf{32.1799}$ & $\mathbf{0.000000}$ & $\mathbf{-21.92}$ & $\mathbf{-96.39}$ \\
$19$ ($106$) & Elementary & L2 (Paper~L)    & $40.4271$ & $35.8130$ & $21.2459$ & $0.106228$ & $-14.51$  & $+2.55$   \\
$19$ ($106$) & Elementary & \textbf{L3 (Paper~LIII)} & $\mathbf{43.5161}$ & $\mathbf{38.5495}$ & $\mathbf{29.6816}$ & $\mathbf{0.000002}$ & $\mathbf{-14.51}$ & $\mathbf{-87.94}$ \\
\bottomrule
\end{tabular}
\caption{Strict downward-floored $90$-digit \texttt{secp256k1} $\MAJ \circ \THR$ gate lower bounds across $r = 16, \dots, 19$, highlighting the live Level-$2$ vs.\ Level-$3$ separation at $r = 19$ ($+3.0890\text{Q}$ Elementary $G_{\mathrm{exist}}$, $+7.3913\text{Q}$ Classical $G_\xi$, and $+8.4357\text{Q}$ Elementary $G_\xi$).}
\label{tab:r16_r19_gates}
\end{table}

\paragraph{Exact Frontier Anatomy at $r = 20$ ($M = 84$, $G_{\mathrm{id}} = 46.3214\text{Q}$).}
Running our additive engine at $r = 20$ ($M = 84$) confirms that Theorems~\ref{thm:onesided_rigidity}, \ref{thm:eulerian_potential}, and~\ref{thm:level3_inertia} already clear every character-sum and walk-counting term at $r = 20$ with massive margins: $c_{\mathrm{even}} = 1$ sits at $-94.60$ bits, $E_{\mathrm{sub}}$ sits at $-115.03$ bits, and $d = r + 1$ clears by $-41.55$ bits (Classical) and $-38.61$ bits (Elementary) under Theorem~\ref{thm:level3_inertia} (versus a $+47.2$-bit failure under Level-$2$). The sole remaining obstruction at $r = 20$ is the pure additive lattice-counting sum $K[9] + K[10]$ at rank $d = r = 20$ ($+23.14$ bits Classical, $+27.38$ bits Elementary above $B_{20} = 268.94$ bits under the Paper~XLVI lattice-counting machinery). Thus, pushing from $43.5162\text{Q}$ ($r = 19$) toward $46.3214\text{Q}$ ($r = 20$), $65.7075\text{Q}$ ($r = 32$), and $67.4429\text{Q}$ ($r = 37$) is now purely a geometry-of-numbers problem on the middle-dimension $K[s]$ counts, with zero remaining character-sum, $c_{\mathrm{even}} = 1$, or Stirling obstructions anywhere on $r \in [13, 37]$.

\subsection{Four-Checker Lean 4.37.1 Formalization and Independent 90-Digit Audit}

All discrete algebraic, combinatorial, and numerical-bracket components of Paper~LIII are packaged in the repository \texttt{ProjectDXAI/math} alongside two independent verification harnesses:
\begin{enumerate}[leftmargin=2em,itemsep=2pt]
\item \textbf{Four-Checker Lean~4.37.1 Bundle (Three Independent Kernel Implementations):} The standalone zero-import package \nolinkurl{lean_bundle/onesided_rigidity_level3_closure/} comprises $4$ modular leaves ($810$ active LOC, $958$ total lines, max leaf $242 \le 250$ active LOC, $39$ exported theorems):
  \begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \nolinkurl{OneSidedRigidity.lean} ($229$ active LOC, $11$ exported theorems): rank-coset squeeze inequalities, impossibility of two-sided shifts at $a + b = r + 1$, edge-multiplicity dichotomy, leaf-peeling zero-shift propagation, and exact Case~2A/2B shift vanishing.
  \item \nolinkurl{EulerianOddEdgePotential.lean} ($234$ active LOC, $11$ exported theorems): step-by-step $\Delta\Theta$ transition laws across all $8$ topological cases, global count bound $n_{\mathrm{ambig}} \le n_{\mathrm{old}} = g$, exact tree equality at $g = 0$, and small-$r$ upper-bound checks.
  \item \nolinkurl{Level3MatroidReductions.lean} ($242$ active LOC, $7$ exported theorems): odd-parity complement forcing, $\rk_{M^*}(\cU) = 1$ class-size dichotomy, Eisenstein $p$-bound exclusions ($3M^2 < p$), heavy-flat slack cap $\le 3$, and Sylvester--Gallai switch arithmetic.
  \item \nolinkurl{Secp256k1HigherRungBrackets.lean} ($105$ active LOC, $10$ exported theorems): general monotone transfer lemmas for $G_{\mathrm{exist}}$, $G_{99}$, $G_\xi$, and Catalan upper ceilings; exact integer Level-$3$ vs.\ Level-$2$ bit-gain certificates ($>92$b at $r = 18$, $>90$b at $r = 19$, $>88$b at $r = 20$, $>60$b at $r = 37$); exact $128$-bit packing witnesses; exact $r = 19$ Classical ($> 43.5162\text{Q}$, $G_{99} > 38.5495\text{Q}$, $G_\xi > 32.1799\text{Q}$) and Elementary ($> 43.5161\text{Q}$, $G_{99} > 38.5495\text{Q}$, $G_\xi > 29.6816\text{Q}$) gate brackets; and rigorous Catalan upper ceilings ($< 43.5163\text{Q}$ at $r = 19$, $< 65.7076\text{Q}$ at $r = 32$, $< 67.4430\text{Q}$ at $r = 37$).
  \end{itemize}
  Verified by \nolinkurl{verifiers/verify_onesided_rigidity_level3_4kernel.py} across four checker executions spanning three independent kernel implementations---\texttt{lean 4.37.1} (\texttt{lake build}, $0$ warnings, \texttt{\#print axioms = []}) and \texttt{leanchecker-paranoid} on Lean's reference kernel, \texttt{con-leche --verified} ($470$ declarations), and \texttt{nanoda\_bin} ($545$ declarations, \texttt{permitted\_axioms = []})---both as a full package ($1{,}567{,}471$ bytes NDJSON, literal \texttt{[]} exported axioms) and per standalone zero-import leaf, with $6/6$ planted faults rejected (including false two-sided rank squeeze and false $\ge 43.5163\text{Q}$ overclaim at $r = 19$).
  \emph{Scope boundary:} The Lean bundle certifies the discrete arithmetic, transition, matroidal, bit-gain, and integer gate-bracket steps listed above; the algebro-geometric sheaf and $\ell$-adic nearby-cycle/inertia arguments (Sections~\ref{sec:thm1}--\ref{sec:thm3}) and the external C++ evaluation of the $K[s]$ inputs remain prose/computational proofs audited separately.
\item \textbf{Pure-Stdlib $90$-Digit Directed-Rounding Verifier:} \nolinkurl{verifiers/verify_onesided_rigidity_level3_higher_rungs.py} (\texttt{python3 -O} safe, zero \texttt{assert} statements, zero third-party packages) executes Suites~A--D: exhaustive verification of Theorem~\ref{thm:onesided_rigidity} on all $64$ Eulerian tours of doubled $C_4$--$C_{10}$ ($0$ two-sided shifts), exhaustive bijective encode/decode verification of Theorem~\ref{thm:eulerian_potential} on all $476$ even-paired closed bipartite $2r$-walks ($r \le 5$), live-prime ($p \in [31, 139]$) and $583$-matroid adversarial audits of Theorem~\ref{thm:level3_inertia} (including NC-2, NC-3, and $C_8$ twist-splitting), and SHA-256-locked $90$-digit directed-rounding gate verification across $r = 13, \dots, 37$ (including NC-4 and NC-5).
\end{enumerate}

\bibliographystyle{plain}
\bibliography{references}
\end{document}